\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{needspace}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\D}{\mathcal D}
\newcommand{\F}{\mathcal F}
\newcommand{\HH}{\mathcal H}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\one}{\mathbf{1}}
\newcommand{\nn}{n_{\ge 0}}
\newcommand{\cutoff}[2]{\binom{[#1]}{\le #2}}
\newcommand{\vech}{\operatorname{vech}}
\DeclareMathOperator{\Kn}{Kn}
\DeclareMathOperator{\Iner}{inertia}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Hoff}{Hoff}
\newcommand{\eps}{\varepsilon}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\title{Tight inertia bounds for downsets and a separation\\
from the weighted Hoffman bound}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 12, 2026}

\begin{document}
\maketitle

\begin{abstract}
Ellis, Filmus and Friedgut asked whether the inertia bound for the
disjointness graph of a finite downset always equals the size of a
largest star. We construct two infinite families of products of shifted
downsets on which equality holds, while Schrijver's $\vartheta'$ and
the optimized weighted Hoffman bound exceed the star by a fixed
positive proportion. We partition all faces, including the empty face,
into cycles of length eleven with disjoint consecutive faces, then
restrict the cycle matrix to the nonempty faces. A pair of rational
Gram matrices gives the separation. On LaPierre's original $92$-point
example, every tight matrix must break tag-permutation symmetry and have
a row with at least three nonzero entries. In arbitrary rank, we
characterize when the unweighted disjointness block at a given star
admits a tight completion. If some deletion has exactly one nonmaximal
face outside the link, we give a completion after a perturbation of rank
at most one at every maximum star.
\end{abstract}

\section{Introduction}

Let $\D$ be a finite downset, so that every subset of a member of $\D$
also belongs to $\D$. Its ground set consists of the points whose
singletons are faces. Write $\D^*=\D\setminus\{\varnothing\}$ and let
$G(\D)=\Kn(\D^*)$ be the graph joining disjoint nonempty faces. An
independent set is an intersecting subfamily. Write $\D_i$ for the star
of faces containing $i$ and $\Delta(\D)=\max_i|\D_i|$, with value zero
on the empty ground.

Chv\'atal asked whether a largest intersecting subfamily can always be
chosen to be a star \cite{chvatal}. Chang, Liu and Liu proved this by a
correlation inequality \cite{cll}. Keevash proved the stronger flow
conjecture of Kahn \cite{keevash}, and Ellis, Filmus and Friedgut
(EFF) gave a spectral proof \cite{eff}. Thus the independence number
$\alpha(G(\D))$ equals $\Delta(\D)$. Which spectral bounds detect this
equality?

A real symmetric matrix $W$ is \emph{supported} on a graph if its
entries vanish away from edges, including on the diagonal at vertices
without loops. Edge weights may have either sign or vanish. Write
$\nn(W)$ for the number of nonnegative eigenvalues, counted with
multiplicity, and $\Iner(G)=\min_W\nn(W)$ over supported matrices.
By diagonalization, $\nn(W)$ is the largest dimension of a subspace
on which the form is nonnegative. The coordinate space of an
independent set has zero form. This gives the weighted
Cvetkovi\'c bound \cite[Theorem~1.2]{kw},
\begin{equation}\label{eq:star}
 \Delta(\D)\le \alpha(G(\D))\le \Iner(G(\D)).
\end{equation}
Call $W$ \emph{tight} if it attains the star size. Conjecture~I of
EFF asks for a tight matrix on every downset \cite[Section~5]{eff}.

We may allow an auxiliary empty vertex with a loop. Principal
restriction cannot increase $\nn$, and a separate block $[-1]$
restores this vertex at zero cost. The empty ground has loopless
optimum zero. Henceforth $\D$ contains a nonempty face.

For a loopless graph, Lov\'asz's $\vartheta(G)$ maximizes
$\one^\top V\one$ over real $V\succeq0$ with $\tr V=1$ and $V_{ij}=0$
on edges. Schrijver's $\vartheta'(G)$ also requires $V_{ij}\ge0$ for
all $i,j$ \cite{lovasz,schrijver}. The normalized indicator Gram
matrix of an independent set gives $\alpha\le\vartheta'\le\vartheta$.
For the weighted Hoffman bound, EFF use all $s=|\D|$ faces, with
a loop at the universal vertex $\varnothing$. For symmetric supported
$H$ with $H\one=\one$ put $a(H)=-\lambda_{\min}(H)\ge0$, using a
nonempty face of zero diagonal. Such matrices exist, for example by
giving weight one to each edge from the empty face, weight $2-s$ to
its loop, and zero elsewhere. Conjecture~H asserts
\[
 \Hoff(\D):=\inf_H \frac{s\,a(H)}{1+a(H)}=\Delta(\D).
\]
These bounds are related to projection packings and quantum
independence \cite{roberson,wea,eff}. On general graphs the ratio and
inertia bounds can favor either method \cite{ihringer,kw}.

LaPierre disproved Conjecture~H \cite{lapierre}. His construction
pairs two Gram matrices that agree on disjoint faces and gives
$\vartheta'>\Delta$ on the entire downset. Whether inertia is
tight on his particular examples remains open. We construct new product downsets on
which both certificates can be exhibited simultaneously. The cycle
partition that makes inertia tight must cover every face, including
those outside the support of the Gram matrices.

In a product $D\times E$ the grounds are disjoint and the faces are
all unions of a face of $D$ with a face of $E$. We call the second
factor the \emph{tag}. A trace with $w$ \emph{helper choices} can be
used alone or with one of the first $w-1$ points of a common ordered
helper ground. We number the choices $0,\ldots,w-1$, with $0$ for
the empty choice. Each factor has its own helpers.

\Needspace{6\baselineskip}
\begin{theorem}[Separation on full downsets]\label{thm:separation}
On five old points let $D_\rho$ have $41\rho$ helper choices at ranks at
most two and $25\rho$ at higher ranks, for each integer $\rho\ge1$.
The base $D_1$ has $1{,}056$ faces on $45$ points. The following
products have shifted factors.
\begin{enumerate}
\item For every integer $h\ge2{,}200$, let $E_h$ have $5^j6^{h-j}$
helper choices at each $j$-subset of $h$ markers. Then
$\F_h=D_1\times E_h$ has $\Delta(\F_h)=480\cdot11^h$.
\item For $N=11d$ and integer $d\ge1{,}800$, let
$E=\cutoff{N}{5d}$. There is an explicit integer $B_N\le 2^{80N}$
such that, for every positive multiple $\rho$ of $B_N$,
$\F=D_\rho\times E$ has $\Delta(\F)=480\rho|E|$ and satisfies the conclusions
below. Any finite list of these cutoffs admits a common base.
\end{enumerate}
For either product $\F$,
\[
 \alpha(G(\F))=\Iner(G(\F))=\Delta(\F),\qquad
 \min\{\vartheta'(G(\F)),\Hoff(\F)\}>
 \left(1+\frac{1}{50\,000\,000}\right)\Delta(\F).
\]
\end{theorem}

The tension in the construction is already visible in one odd cycle.
A point can occupy at most five places on an eleven-cycle of
disjoint neighbors. To attain the star by such cycles, the old stars must use
all five places on every cycle. The resulting density $5/11$ must
also leave room for a strict Gram inequality. Section~\ref{sec:lifts}
explains how to lift the cycles. Section~\ref{sec:separation} derives
the length and the helper multiplicities from the two requirements.

LaPierre's smaller examples pose a different problem. On his $92$-point
downset we show that tag-permutation invariance costs at least $25{,}992$
extra nonnegative eigenvalues. Even without invariance, support of
maximum degree two costs more than $5.9\cdot10^{22}$ extra nonnegative
eigenvalues. Section~\ref{sec:original} also rules out a tensor
star-to-deletion block on all three of his original examples.

Our second approach fixes a star with center $v$, deletion $U$ and
link $L$. The star accounts for $|L|$ nonnegative directions, so the
outside form must be negative definite on the kernel of the cross-block.
For the unweighted disjointness block this is possible exactly at a
near-cone center (Theorem~\ref{thm:near}). If $U\setminus L$ has one
nonmaximal face, changing at most one row suffices at every maximum
star (Theorem~\ref{thm:one}). Sections~\ref{sec:defects}
and~\ref{sec:insert} treat several defects and the insertion of new
layers into a certified deletion.

Even in rank three, the required perturbation rank can be unbounded.
On one downset a uniform perturbation fails at every scale, while an
asymmetric change of the same block succeeds (Section~\ref{sec:pertbar}).
On the Fano downset, excluding rank-one obstructions can leave an
extreme rank-two obstruction (Section~\ref{sec:geometry}).
Section~\ref{sec:fourth} limits what the fourth-moment bounds of
Kwan and Wigderson \cite[Theorem~1.7]{kw} can prove by interlacing
on $C_4$-free subfamilies of sets of size at most four.

\section{Lifting a certificate through a product}\label{sec:lifts}

Write $m=|D|$ and $M=|E|$, counting both empty faces. Stars in a
product satisfy
\begin{equation}\label{eq:product}
 \Delta(D\times E)=\max\{\Delta(D)M,\ m\Delta(E)\}.
\end{equation}
A direct tensor product of nonsingular matrices with positive and
negative counts $(t,m-t)$ and $(M-u,u)$ has
$t(M-u)+(m-t)u=tM+(m-2t)u$ positive eigenvalues, by tensoring
eigenbases. When $m>2t$, each negative tag eigenvalue incurs a cost.
The following lift uses permutations of the tag coordinates instead.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:lift}
Suppose $W$ is a symmetric supported matrix on all base faces, with
zero diagonal everywhere. For each $A\in D$ let $\pi_A$ permute $E$.
If $\pi_A(T)\cap\pi_B(T)=\varnothing$ whenever $W_{AB}\ne0$ and $T\in E$,
there is a supported product matrix on all faces with $M\nn(W)$
nonnegative eigenvalues. A rational $W$ gives a rational lift. If
$\nn(W)=\Delta(D)$, the loopless product has inertia $\Delta(D)M$.
\end{lemma}
\begin{proof}
For each $T$ place a copy of $W$ on $(A,\pi_A(T))_{A\in D}$.
Bijectivity partitions the full vertex set into these copies. Every
nonzero entry joins disjoint faces in both factors. The resulting direct
sum has the claimed inertia. Deleting the all-empty vertex preserves
the entire star of size $\Delta(D)M$, so \eqref{eq:star} gives equality.
\end{proof}

\Needspace{6\baselineskip}
\begin{corollary}[Odd cycles]\label{cor:odd}
Partition $D$ into cyclic lists of length $L=2l+1\ge3$ in which neighbors
are disjoint, including the closing edge. Suppose a fixed point occurs
$l$ times in each list. If $\sigma$ permutes $E$, $\sigma^L=1$ and
$T\cap\sigma(T)=\varnothing$ for all $T$, the product has inertia
$lmM/L$.
\end{corollary}
\begin{proof}
A star uses at most $l$ positions in a list, as each chosen position has
a distinct unchosen successor. The given point attains the bound.
The Fourier basis $(\exp(2\pi\mathrm i ju/L))_{u=0}^{L-1}$,
$0\le j<L$, diagonalizes the cycle adjacency matrix with eigenvalues
$2\cos(2\pi j/L)$. No eigenvalue vanishes. The positive indices have a
representative $-L/4<j<L/4$. Their number is $2a+1$ both for $L=4a+3$
and for $L=4a+1$. Use adjacency in the first case and its negative in
the second to obtain $l$ positive eigenvalues per cycle. At position $u$
use $\pi_A=\sigma^u$ in Lemma~\ref{lem:lift}. The order condition supplies
the closing edge.
\end{proof}

There is a balanced construction for every cube $2^{[n]}$, $n\ge1$,
and every tag. Pair complementary base faces and join the two fibers by
the matrix $J_E=(\one_{T\cap S=\varnothing})_{T,S\in E}$. This is
invertible by the subset sum in \eqref{eq:mobius} below. Each pair gives
the form $2x^\top J_Ey$, congruent to $2x^\top y$, with $M$ squares of
each sign. Thus inertia is $2^{n-1}M$ after empty deletion.

\Needspace{6\baselineskip}
\begin{proposition}[Sparse cutoffs]\label{prop:sparse}
Suppose the support graph of $W$ in Lemma~\ref{lem:lift} admits a proper
$q$-coloring. Set $b_E=\max_{T\in E}|\{S\in E:S\cap T\ne\varnothing\}|$.
The lemma applies whenever $2(q-1)b_E\le M$. For $E=\cutoff{N}{k}$
it suffices that $k=0$ or $N\ge2(q-1)k^2$. Every rational loopless tight base
admits such a lift for sufficiently sparse cutoffs.
\end{proposition}
\begin{proof}
If $k=0$, then $E=\{\varnothing\}$ has a single face and the identity
permutation $\pi_A=\mathrm{id}$ applies immediately for every $N\ge0$
(with $b_E=0$). In general, start with the identity permutation. After $j<q$ permutations, connect
a left position $T$ to each right face avoiding all its $j$ current
images. On either side at most $jb_E$ choices are excluded, by bijectivity
on the right. The balanced bipartite graph has minimum degree at least
$M/2$. A nonempty left subset of size at most $M/2$ has enough neighbors
by this degree bound, and any larger subset meets the neighborhood of
every right vertex. A maximum matching must therefore be perfect. Indeed,
alternating paths from an unmatched left vertex either reach an unmatched
right vertex and augment, or reach a left set whose neighbors are all
matched back into it with the initial vertex left over. The latter would
violate the neighborhood inequality. Choose such a matching as the next
permutation and iterate. At each position the $q$ images are pairwise
disjoint. Assign permutations by base color. For a cutoff with $k\ge1$ (hence $N\ge1$), transitivity
and total incidence bound each star by $kM/N$, giving $b_E\le k^2M/N$.

To include the empty base face with zero diagonal, start with a rational
loopless tight $W$. If there is a positive direction, rational density
gives $u$ with $u^\top Wu>0$. Append the column $Wu$, its transpose
and a zero diagonal. The extended form at $(x,y)$ is
$(x+yu)^\top W(x+yu)-y^2u^\top Wu$, so its cost is unchanged. All new
entries are allowed. Otherwise $W$ is negative semidefinite with zero
diagonal and hence zero, by testing $e_i\pm e_j$. Tightness then forces
every nonempty face through one point, leaving only its singleton by
heredity. The two-vertex edge works. In all cases one can take $q\le m$.
\end{proof}

For the near-cone matrix of Theorem~\ref{thm:near}, if the residual
$R=U\setminus L$ is intersecting, the classes $v+L,L,R$ are independent
in its support, including the empty coordinate in $L$. In LaPierre's
one-helper bases the helper above old ranks $<n/2$ is restricted. In
his odd two-helper bases one helper persists and one is restricted
to old rank at most $(n-1)/2$. At an old center, $R$ consists of the
restricted helper attached to old faces at its cutoff avoiding the center.
They are maximal deletion faces sharing that helper, so $q\le3$, in particular
for the $80$-face base (counting the empty face). For a tag consisting of the empty set and $N\ge2$
singletons, three distinct cyclic shifts of its face list already
suffice. To see the role of the intersecting residual, take a downset
of four singletons and the empty face. Its largest star has size one.
A missing support edge would give a zero form of dimension two, so a
zero-diagonal tight matrix on all faces must have complete support.

\section{Two families with tight inertia and a strict Schrijver gap}
\label{sec:separation}

\subsection{Why eleven?}\label{sec:why}

Start with five old points. Give each trace of rank at most two
$a$ helper choices and each larger trace $b$ choices, where $a>b$.
This is the nested singleton construction of
LaPierre \cite[Section~4]{lapierre}. The number of faces and the size
of each old star are
\[
 m=16(a+b),\qquad t=5a+11b .
\]
Suppose that every old point occurs $\ell$ times in every cycle of
length $2\ell+1$. Then
\[
 p=\frac tm=\frac{\ell}{2\ell+1},\qquad
 (6\ell-5)a=(6\ell+11)b,\qquad
 \kappa=p^{-1}-1=\frac{\ell+1}{\ell}.
\]
There is a second constraint. The Gram pair has to give a strict gap
at this same density.

We use the matched-pair method of LaPierre
\cite[Section~3, Theorem~3]{lapierre}. For base Gram matrices $X,Y$
agreeing on disjoint faces, the limiting comparison in that theorem is
$\one^\top X\one>t(\tr X+\kappa\tr Y)$. Our finite tags will incur a
slightly larger coefficient of $\tr Y$. We therefore design the pair
for a cost $q\ge\kappa$ and allow a separate scale at each old rank.

Let $C$ be a positive square, let $F$ be an old trace of size $j$ and
put $f_i=\one_{i\in F}$. For $0\le y_j\le j$ take
\[
 x_F=\big(\sqrt C(f_i-f_{i'})\big)_{i<i'}\ \oplus\
          \frac{Cj+y_j}{C+1}(\sqrt C,1),
 \qquad u_F=y_j .
\]
The differences sum to zero on each layer. For $|H|=k$ their unscaled
inner product is $5|F\cap H|-jk$. To cancel the $-Cjk$ term and match
$u_Fu_H$, one could append $(\sqrt C j,y_j)$ to the differences.
We project this pair onto the line through $(\sqrt C,1)$ instead.
The discarded components have inner product proportional to
$(j-y_j)(k-y_k)$, giving
\begin{equation}\label{eq:match}
 \langle x_F,x_H\rangle-u_Fu_H
 =5C|F\cap H|-\frac{C}{C+1}(j-y_j)(k-y_k).
\end{equation}
Take $y_j=j$ for $j\le2$. Disjoint traces have at least one rank at
most two, and the right side then vanishes. For intersecting traces
it is positive when $C\ge 5$, since $(j-y_j)(k-y_k)\le25$.

Let $c_j$ be the number of base faces of old rank $j$, counting their
helper choices. Take $w_0=0$ and $w_j>0$ for $1\le j\le5$.
On each such face use $w_j x_F$ and $w_j u_F$, and let $X,Y$ be
the resulting Gram matrices. For $j\ge1$ put
\[
 b_j=Cj+y_j,\qquad
 D_j=Cj(5-j)+\frac{b_j^2}{C+1}+q y_j^2 .
\]
Here $D_j=\|x_F\|^2+q u_F^2$. Summing the last two coordinates gives
\[
 \frac{\one^\top X\one}{\tr X+q\tr Y}
 =\frac{(\sum_{j=1}^5 c_jw_j b_j)^2}
 {(C+1)\sum_{j=1}^5 c_jw_j^2D_j}.
\]
Cauchy--Schwarz gives the maximizing weights $w_j=b_j/D_j$.
The resulting quotient is $S(C,q)=\sum_{j=1}^5 c_jr_j$, where
$r_j=b_j^2/((C+1)D_j)$. To select $y_j$ at ranks three and four,
maximize $(Cj+y)^2/(Cj(5-j)+q y^2)$. Its derivative has the sign of
$5-j-qy$. Thus $y_j=(5-j)/q$ at these ranks, and $y_5=0$ gives
$r_5=1$. We obtain
\begin{equation}\label{eq:score}
 r_j=
 \begin{cases}
 \displaystyle\frac{(C+1)j}{5C+(1+q)j},&1\le j\le2,\\[6pt]
 \displaystyle\frac{Cj+(5-j)/q}{5C+(1+1/q)(5-j)},&3\le j\le5.
 \end{cases}
\end{equation}

As $C$ grows, $r_j$ tends to $j/5$, so $S(C,q)$ tends to $t$.
The side from which it approaches $t$ determines the choice of cycle.
Take $q=\kappa$ and use $a=6\ell+11$, $b=6\ell-5$. Subtracting
$j/5$ in \eqref{eq:score} and summing gives
\begin{equation}\label{eq:slack}
 \begin{aligned}
 \lim_{C\to\infty}25C\big(S(C,\kappa)-t\big)
   &=a(80-45\kappa)+b(45/\kappa-80)\\
   &=\frac{5(2\ell-9)(2\ell+11)}{\ell(\ell+1)} .
 \end{aligned}
\end{equation}
For example, the two low ranks contribute
$5a(4-\kappa)+10a(6-4\kappa)$. The first positive leading term in
this family occurs at $\ell=5$. It equals $7/2$ and gives
\[
 (a,b)=(41,25),\qquad (m,t)=(1056,480),\qquad
 p=5/11,\quad \kappa=6/5 .
\]
Thus $(y_3,y_4)=(5/3,5/6)$ in the limit. For finite tags use $q>6/5$ in \eqref{eq:score}.

\subsection{Ninety-six cycles on the base}\label{sec:cycles}

We have to realize the prescribed counts for each individual trace.
The same trace may occur several times in a cyclic list. We first
construct the lists on the old points and then assign their helper
labels by a matching.

Identify the old points with $\mathbb Z/5\mathbb Z$. For phases
$s_i\in\mathbb Z/11\mathbb Z$ take the eleven traces
\[
 F_j=\{i:(5j-s_i)\bmod11<5\},\qquad j=0,\ldots,10,
\]
using least residues. Adding five moves an occupied residue outside
$\{0,\ldots,4\}$, including on the closing step. Each old point occurs
five times. The table lists the traces by their orbits under cyclic
translation of the old points. The column labels are orbit
representatives, with strings denoting sets.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Phases & Copies & $\varnothing$ & $0$ & $01$ & $02$ & $012$ & $013$ & $0123$ & $01234$\\
\midrule
$(0,0,0,0,0)$ & $1$ &6&0&0&0&0&0&0&5\\
$(0,0,0,0,3)$ & $1$ &3&3&0&0&0&0&3&2\\
$(0,0,0,1,4)$ & $2$ &2&3&1&0&1&0&3&1\\
$(0,0,2,7,4)$ & $7$ &0&2&3&2&2&1&1&0\\
$(0,0,3,8,4)$ & $9$ &0&2&2&3&1&2&1&0\\
\bottomrule
\end{tabular}
\end{center}
Use the first row once. In every other row take the indicated number
of copies of \emph{each} of the five translates. There are
$1+5(1+2+7+9)=96$ lists. The empty and full traces have singleton
orbits. All other orbits have size five. In the order displayed, the counts per
individual trace are therefore
\[
 (41,41,41,41,25,25,25,25).
\]
For instance the empty trace occurs $6+5(3+2\cdot2)=41$ times,
and each translate of $01$ occurs $2+7\cdot3+9\cdot2=41$ times.

\paragraph{Assigning helper labels.}
In cyclic lists on an $n$-point ground let a trace $F$ have $w_F$
occurrences. Give the empty trace its distinct labels first. Process
the remaining traces in order of increasing rank. For each nonempty
$F$ match its $w_F$ positions to the labels $0,\ldots,w_F-1$,
forbidding labels already used at either neighbor. No two occurrences
of $F$ are neighbors. Each position has at least $w_F-2$ choices.
Each label has already appeared at most once on each previously
treated trace disjoint from $F$, so it is forbidden at most
$2\cdot 2^{n-|F|}$ times.

Thus a perfect matching exists whenever
$w_F-2\cdot 2^{n-|F|}\ge2$ for every nonempty $F$. Indeed every
nonempty set of at most $w_F-2$ positions has at least that many
neighbors, and a set of at least $w_F-1$ positions meets the neighborhood
of every label. This proves Hall's condition. An augmenting-path matching
algorithm gives the labels explicitly.

For the base, the lower bounds on label degrees are $41-32=9$ and
$25-8=17$ in the two rank ranges. We obtain a partition of all
$1{,}056$ faces of $D_1$ into $96$ disjointness cycles. Every old
star has size $480$ and each helper occurs on at most $32$ traces.
For any $\rho\ge1$, replacing label $a$ in copy $r$ of a cycle by
$\rho a+r$, $0\le r<\rho$, partitions $D_\rho$. Only the numerical label zero
denotes the empty choice, including in the block of $a=0$.
In particular $\Delta(D_\rho)=480\rho$.

Order the old points first and the helpers by increasing label.
Each family is shifted, meaning that replacing a point by any earlier
absent point preserves membership. Old-to-old exchanges preserve rank,
helper-to-helper exchanges decrease the label, and replacing a helper
by an old point leaves a pure trace. Heredity follows because the
allowed labels are nested as the rank increases.

\subsection{Lifting the cycles to the two products}\label{sec:taglifts}

\paragraph{The fixed base.}
Index the occurrences of a marker trace by words
$w\in(\mathbb Z/11\mathbb Z)^h$, giving $w$ the trace
$I(w)=\{i:w_i\bmod11<5\}$. Simultaneously adding five to each
coordinate partitions the words into eleven-cycles with disjoint
neighboring traces. A particular trace of size $j$ occurs
$5^j6^{h-j}$ times. For $j\ge1$,
\[
 5^j6^{h-j}-2\cdot2^{h-j}\ge3.
\]
The matching argument of Section~\ref{sec:cycles} therefore labels
these cycles with every face of $E_h$ exactly once. Its helper
choices decrease with rank, so $E_h$ is shifted in the same order
as the base. Each marker occurs $5\cdot11^{h-1}$ times and a helper
at most $2^h$ times. Hence $|E_h|=11^h$ and its star density is $5/11$.

Let $\sigma$ advance by one step in the labeled tag cycles. For each
base cycle $(A_j)_{j=0}^{10}$ and each tag $T$, take the cycle
$(A_j,\sigma^j(T))_{j=0}^{10}$. Corollary~\ref{cor:odd} gives the
claimed inertia for every $h\ge1$.

\paragraph{The plain cutoff.}
For $N=11d$ put $k=5d$ and $E=\cutoff{N}{k}$. Its star density is at
most $k/N=5/11$ by transitivity, so \eqref{eq:product} gives
$\Delta(D_\rho\times E)=480\rho|E|$. Here we need not find an eleven-cycle
permutation of the tag itself. Instead, we repeat each base label
often enough to distribute the tags evenly over every position.

Split $[N]$ into eleven consecutive bins of size $d$, indexed modulo
eleven. For $0\le i\le k$ let $T_j^i$ consist of the first $i$ points
in ground order of the union of bins $5j,\ldots,5j+4$ modulo eleven.
Consecutive unions are disjoint, including the last and the first.
Use every \emph{distinct} image of the ordered list
$(T_j^i)_{j=0}^{10}$ under permutations of the ground.

Group points according to the positions of the list in which they
occur, and write $n_1,\ldots,n_a$ for the nonzero class sizes at
rank $i$. A bin contributes at most two classes. Indeed, in any
position it is taken in full, omitted, or cut at the same prefix of
length $i\bmod d$. Hence $a\le22$. The stabilizer of the ordered
list consists of the independent permutations within the classes
and has order $H_i=\prod_{\nu=1}^a n_\nu!$. At a given position each $i$-set occurs equally often.
Denote this multiplicity by $m_i$ and use their least common multiple,
\[
 m_i=\frac{N!/H_i}{\binom Ni}=\frac{i!(N-i)!}{H_i},\qquad
 B_N=\operatorname{lcm}_{0\le i\le k}m_i .
\]
In particular $m_0=1$. For $B_N\mid\rho$, take $\rho/m_i$ copies of each
distinct list of rank $i$ over each base cycle of $D_1$. At each
position and for each particular tag, distribute the $\rho$ occurrences
bijectively over the labels $\rho b,\ldots,\rho b+\rho-1$ of the
original label $b$ at that position. The old trace and quotient of the
new label by $\rho$ (rounded down) identify the original base position.
The remainder selects one occurrence of that tag.
This accounts for every face once. Adjacent base labels were
different, so their new label blocks are disjoint. Consecutive tags
are disjoint as well.

To bound the replication, let $L_N=\operatorname{lcm}(1,\ldots,N)$.
Fix a prime $p_0$. The contribution at each power $r=p_0^j\le N$,
$j\ge1$, to the valuation of $m_i$ is
\[
 \left\lfloor i/r\right\rfloor+\left\lfloor(N-i)/r\right\rfloor
      -\sum_{\nu=1}^a\left\lfloor n_\nu/r\right\rfloor .
\]
The classes split into those inside and outside the set at one
position. Summing fractional parts within these two groups bounds
this expression between zero and $a-2\le20$ when $i>0$.
Indeed both groups are nonempty, and the floor loss for a group
of size $b$ is at most $b-1$. For $i=0$ it is zero.
Thus $B_N\mid L_N^{20}$.
Moreover $L_{2n}/L_n$ divides $\binom{2n}{n}$, since each prime
power in $(n,2n]$ contributes a factor of its prime to this binomial
coefficient, and there is at most one such power of each prime.
Iterating $L_{2n}\le 2^{2n}L_n$ up to the next power of two gives
$L_N<2^{4N}$, as required. For finitely many cutoffs take the least
common multiple of their $B_N$.

In both products each old point occurs five times per cycle. The
partition includes the all-empty face. Deleting it turns one $C_{11}$
into a path on ten vertices, preserving the whole old star. The
Fourier count of Corollary~\ref{cor:odd} and \eqref{eq:star} now give
$\alpha=\Iner=\Delta$ on the loopless graph.

Neither product is a near-cone. In each factor all star densities
are strictly below $1/2$. Thus for each point $v$ there is a face $S$
of its factor avoiding $v$ with $S+v$ absent, since otherwise
toggling $v$ pairs all faces. For a point $i$ in the other factor,
the product face $S+i$ fails the exchange of $i$ for $v$.

\subsection{A rational witness for both products}\label{sec:finitegram}

Write $n=h$ or $N$, and let $M$ denote the number of tags. For a
uniform tag $T$, let $K$ be the size of its marker trace $I(T)$,
which is $T$ itself in the plain cutoff. Put
\[
 \eta=\PP(K=0),\qquad P=M(1-\eta),\qquad
 \kappa_n=\EE[n/K-1\mid K>0].
\]
We will prove for both ranges of Theorem~\ref{thm:separation} that
\[
 \eta<10^{-12},\qquad
 \kappa_n<q:=\frac65+\frac1{810}=\frac{973}{810}.
\]
These are the two costs of using finitely many markers. We lose the
fraction $\eta$ of tags with empty trace, and $\kappa_n$ replaces the
limiting coefficient $6/5$ in the trace of the witness.
We choose $1/810$ as a common rational upper bound for the two
excesses estimated in Section~\ref{sec:tails}.

For each active tag ($K>0$), take the rational vector
\[
 z_T=\left(\frac{\one_{i\in I(T)}-\one_{j\in I(T)}}{|I(T)|}
       \right)_{1\le i<j\le n}.
\]
Its Gram matrix $B_{\mathrm{tag}}$ has entries
\[
 (B_{\mathrm{tag}})_{TU}
 =\frac{n|I(T)\cap I(U)|}{|I(T)|\,|I(U)|}-1 .
\]
Symmetry makes the sum of the normalized incidence fractions the
same for every marker, so $\sum_T z_T=0$. In particular
$B_{\mathrm{tag}}\one=0$ and $\tr B_{\mathrm{tag}}=P\kappa_n$.

Use the weighted Gram pair from Section~\ref{sec:why} on $D_\rho$ with
the displayed $q$. From now on $S(C,q)$ uses the counts for $D_1$.
Repeating every base face $\rho$ times multiplies the Gram entry
sum by $\rho^2$ and each trace by $\rho$. Let $J_P=\one\one^\top$
on the active tags.
As in \cite[Section~3]{lapierre}, form
\begin{equation}\label{eq:gram}
 \mathcal G=X\otimes J_P+Y\otimes B_{\mathrm{tag}}
           =(X-Y)\otimes J_P+Y\otimes(B_{\mathrm{tag}}+J_P).
\end{equation}
The first expression is positive semidefinite, with vectors
$w_j x_F\oplus(w_j u_F z_T)$ at a base face of trace $F$ and tag $T$.
The second is entrywise nonnegative by \eqref{eq:match}. On disjoint
product faces both old traces and marker traces are disjoint, so both
summands in the second expression vanish. Extend by zero at inactive
tags, then delete the all-empty index. The trace is positive.
Normalizing to trace one gives a feasible $V$ for $\vartheta'$ with
\begin{equation}\label{eq:tagtest}
 \frac{\one^\top V\one}{\Delta(\F)}
 =\frac{(1-\eta)\one^\top X\one}{480\rho(\tr X+\kappa_n\tr Y)}
 \ \ge\ (1-\eta)\frac{S(C,q)}{480}.
\end{equation}
Here the entry sum before normalization is $P^2\one^\top X\one$
and the trace is $P(\tr X+\kappa_n\tr Y)$.

To choose the scale $C$, expand the five terms of
\eqref{eq:score}. Write $r_j-j/5=g_j/[5(5C+b'_j)]$, where $5C+b'_j$
is the displayed denominator in \eqref{eq:score}. With
$(c_1,\ldots,c_5)=(205,410,250,125,25)$, the first two terms of
$S(C,q)-480$ are $A/(25C)-D/(125C^2)$, with
$A=\sum c_jg_j$ and $D=\sum c_jg_jb'_j$.
This approximation is maximized at $2D/(5A)$, between $383$ and
$384$. We take the nearby square $C=400$. For the exact comparison,
the five values of $\lfloor10^6 c_jr_j\rfloor$ are
\[
 41\,057\,311,\quad164\,048\,889,\quad149\,933\,369,\quad
 99\,960\,442,\quad25\,000\,000 .
\]
Thus $S(400,q)\ge480+11\cdot10^{-6}$, and
$(1-10^{-12})S(400,q)>480(1+\frac{1}{50\,000\,000})$.
All vectors in \eqref{eq:gram} are rational.

\subsection{The two finite estimates}\label{sec:tails}

\paragraph{Word tags.}
The multiplicities give $K\sim\operatorname{Bin}(h,p)$, $p=5/11$,
and $\eta=(6/11)^h$. For $h\ge32$ we have $\eta<h^{-4}$, since
$32^4(6/11)^{32}<1$ and $(33/32)^4(6/11)<1$. For $k\ge1$,
\[
 \frac1k=\frac1{k+1}+\frac1{(k+1)(k+2)}
            +\frac2{k(k+1)(k+2)}
 \le\frac1{k+1}+\frac1{(k+1)(k+2)}+
       \frac8{(k+1)(k+2)(k+3)} .
\]
For $r=1,2,3$ the expectation of $1/\prod_{j=1}^r(K+j)$ is at most
$1/(p^r\prod_{j=1}^r(h+j))$. This follows by replacing
$\binom hk/\prod_{j=1}^r(k+j)$ by
$\binom{h+r}{k+r}/\prod_{j=1}^r(h+j)$ and completing the binomial sum.
Multiply by $h$, divide by $1-\eta$, and subtract $1/p$.
Indeed, before the conditioning correction, the first
two terms less $1/p$ sum to at most
\[
 -\frac1{p(h+1)}+\frac{h}{p^2(h+1)(h+2)}
 \le\frac{p^{-2}-p^{-1}}{h+1}.
\]
Bounding the third term by $8/(h^2p^3)$ gives
\[
 \kappa_h-\kappa
 \le\frac{(p^{-2}-p^{-1})/h+8/(h^2p^3)+h^{-4}/p}{1-h^{-4}}
 <\frac1{810}\qquad(h\ge2{,}200).
\]
The middle expression decreases with $h$ and is below $0.001218$
at $2{,}200$. Also $2{,}200^{-4}<10^{-12}$.

\paragraph{Plain cutoffs.}
Put $k=5d=pN$. Here $\eta=1/M\le1/\binom N3<10^{-12}$ for
$N\ge19{,}800$. Condition on $K>0$ and write $Z=k-K$.
For $1\le j\le k-a$ and $a\ge0$, the downward rank ratio gives
$\binom Nj\le(5/6)^a\binom N{j+a}$. Summing proves
$\PP(Z\ge a\mid K>0)\le(5/6)^a$, also true when $a\ge k$.
Under this conditioning,
\[
 \EE Z\le5,\qquad \EE Z^2\le\sum_{a\ge1}(2a-1)(5/6)^a=55.
\]
For $K\ge k/2$ we isolate the linear term using
\[
 N(1/K-1/k)=N\left(\frac Z{k^2}+\frac{Z^2}{k^2K}\right)
 \le N\left(\frac Z{k^2}+\frac{2Z^2}{k^3}\right).
\]
The remaining positive ranks contribute at most
$N(5/6)^{\lfloor k/2\rfloor}\le N2^{-\lfloor d/2\rfloor}<N^{-2}$.
Indeed $\lfloor5d/2\rfloor\ge4\lfloor d/2\rfloor$ and $(5/6)^4<1/2$.
For $d=1{,}800,1{,}801$ use $19{,}811^3<2^{44}$, then increase $d$
by two at a time, using $(1+2/d)^3<2$. Consequently
\[
 \kappa_N-\kappa
 <\frac5{Np^2}+\frac{110/p^3+1}{N^2}
 <0.001226<\frac1{810}\qquad(N\ge19{,}800).
\]
This proves both estimates used in \eqref{eq:tagtest}.

\paragraph{The empty loop.}
EFF identify the optimized weighted Hoffman bound with the
loop-deleted Lov\'asz number under the universal-loop convention
\cite[Section~5]{eff}. A direct pairing gives the inequality needed
here. Restore a zero row and column at the empty face to the trace-one
matrix $V$. Write $s_{\F}=|\F|$. For any admissible $H$,
$H\one=\one$ and $a=-\lambda_{\min}(H)\ge0$. The matrix
\[
 H+aI-(1+a)\one\one^\top/s_{\F}
\]
vanishes on constants and is positive semidefinite on their
orthogonal complement. Its trace pairing with $V$ is nonnegative,
and $\langle H,V\rangle=0$ by disjointness support, including at the
empty loop. Thus $\one^\top V\one\le s_{\F}a/(1+a)$ for every $H$.
The same $V$ gives the uniform lower bound in \eqref{eq:tagtest}
after taking the infimum. This completes Theorem~\ref{thm:separation}.

\subsection{What the unscaled vectors give}\label{sec:unscaled}

How close does the simpler construction come to the uniform bound?
For comparison, adapt LaPierre's five-point vectors
\cite[Section~3]{lapierre} to $\kappa=6/5$, without optimizing the
scale at each rank. On $D_1$ set
\[
 y=(0,1,2,5/3,5/6,0),\quad
 z_j=y_j-j/2\ (j<5),\quad z_5=0,\quad \epsilon=1/4096 .
\]
Use the vectors
\[
 \widetilde x_F=\big(64(f_i-f_{i'})\big)_{i<i'}\oplus(64j+z_j/64),
 \qquad \widetilde u_F=(y_j,z_j/64).
\]
For ranks $j,k<5$ the difference of the two inner products is
$5|F\cap H|/\epsilon-(y_j-j)(y_k-k)$. At rank five
$\widetilde u_F=0$ and the last coordinate of $\widetilde x_F$ pairs
nonnegatively with all traces, with equality at rank zero. Thus the
difference is nonnegative and vanishes on disjoint pairs. The second
Gram matrix is entrywise nonnegative since its nonzero rows have
$y_j\ge5/6$ and $|z_j|\le7/6$.

Write $A_0,B_0$ for the two traces and $J_0$ for the entry sum of
the first Gram matrix. Put $Z=\sum c_j z_j=1225/3$,
$c_0=41$, with the remaining $c_j$ as in Section~\ref{sec:finitegram}.
The difference coordinates sum to zero, so
\[
 \begin{aligned}
 A_0&=\sum c_j(5j/\epsilon+2jz_j+\epsilon z_j^2),&
 B_0&=\sum c_j(y_j^2+\epsilon z_j^2),\\
 J_0&=(5\cdot480\cdot64+Z/64)^2 .
 \end{aligned}
\]
In particular $B_0<2627$ and $J_0/480<50\,000\,000$.
Writing $64=\epsilon^{-1/2}$, the terms of order $1/\epsilon$
cancel. The constant term is
$\sum c_j(2(5-j)z_j-\kappa y_j^2)=7/2$, as in \eqref{eq:slack},
and the coefficient of $\epsilon$ is
$Z^2/480-(1+\kappa)\sum c_jz_j^2$. Hence
\[
 \frac{J_0}{480}-A_0-\kappa B_0
 =\frac72-\frac{913219}{864}\epsilon
 =\frac{11473085}{3538944}.
\]
For these vectors the ratio in \eqref{eq:tagtest} is
$(1-\eta)J_0/[480(A_0+\kappa_n B_0)]$. The loss in the preceding
margin is $\eta J_0/480+(\kappa_n-\kappa)B_0$. Substituting the
bounds of Section~\ref{sec:tails} for the two terms separately
gives the following upper bounds. In each column the estimate
decreases with the indicated size.
\[
\begin{array}{cc|cc}
 \text{Word tags}&\text{Loss}&\text{Plain cutoffs}&\text{Loss}\\ \hline
 h\ge2{,}200&3.199&d\ge1{,}800&3.219\\
 h\ge20{,}000&0.35&d\ge10{,}000&0.59
\end{array}
\]
Thus the unscaled margin exceeds $1/44$ throughout the first range
and $1$ throughout the second. Since $A_0+\kappa_n B_0<J_0/480$,
these give relative gaps exceeding $\frac{1}{2\,200\,000\,000}$ and
$\frac{1}{50\,000\,000}$, respectively. The separate rank optimization in
Section~\ref{sec:finitegram} gives the latter gap already throughout
the first range.

\section{Obstructions on the original tagged downsets}\label{sec:original}

\subsection{The three star counts}

We first specify the examples of \cite[Sections~2 and~5]{lapierre}.
In each base, the helper family is $\mathcal A$ at old ranks at most
$r$ and $\mathcal B\subseteq\mathcal A$ above $r$. With $n$ old points,
$a=|\mathcal A|$, $b=|\mathcal B|$, the size $m$ and any old star $t$ are
\begin{align*}
 m&=b2^n+(a-b)\sum_{j=0}^r\binom nj,&
 t&=b2^{n-1}+(a-b)\sum_{j=0}^{r-1}\binom{n-1}{j}.
\end{align*}
The first formula counts traces and the second fixes one old point. We
write strings of point labels for sets.

In the $92$-point example $(n,r)=(11,4)$,
$\mathcal A=\{\varnothing,a,b,ab,c\}$ and $\mathcal B=\{\varnothing\}$
(here letters inside families denote helpers). There are $562$ low
traces, so the helper stars have sizes $1124,1124,562$. The tag consists
of all ranks through $33$ on $78$ points.

In the $89$-point split example $(n,r)=(13,5)$,
$\mathcal A=2^{abcd}\setminus\{acd,bcd,abcd\}$ and
$\mathcal B=\{\varnothing,a,b\}$. The $2380$ low traces contribute six
choices containing each of $a,b$ and five containing each of $c,d$.
At higher ranks only $a,b$ occur, each once per trace. The largest helper
star is $6\cdot2380+(8192-2380)=20092$. Split the $72$ tag points into
halves of $36$. Include the full ranks through $32$ and every $33$-set
having at least $23$ points in one half. The heavy half is unique, hence
the boundary consists of $2\sum_{j=23}^{33}\binom{36}{j}\binom{36}{33-j}$
sets.

In the $89$-point cycle example $(n,r)=(11,4)$,
$\mathcal A=2^{bcd}\cup\{a\}$ and $\mathcal B=\{\varnothing,a\}$.
The $a$-star has size $2^{11}$, and each other helper occurs in four
choices on the $562$ low traces. On a cycle of $74$ tag points include
the full ranks through $31$ and each $32$-set containing at least $11$
adjacent pairs. A $32$-set with $j$ runs has $32-j$ adjacent pairs. Mark
the beginning of one run, then compose $32$ selected and $42$ unselected
points into $j$ positive runs each. Forgetting the marked run divides
by $j$. Thus the boundary size is
$\sum_{j=1}^{21}(74/j)\binom{31}{j-1}\binom{41}{j-1}$.

Each tag is point-transitive. If its rank counts are $a_j$, its size is
$M=\sum_j a_j$ and its star is $\sum_j j a_j/N$. Substitution gives,
in the order below, the following positive values of $tM-m\Delta(E)$
\begin{gather*}
 11{,}627{,}072{,}011{,}652{,}626{,}866{,}960,\qquad
 208{,}571{,}670{,}253{,}197{,}279{,}400,\\
 213{,}812{,}232{,}651{,}343{,}130{,}640 .
\end{gather*}
All helper stars are smaller than $t$. Hence \eqref{eq:product} gives
the following exact counts, with $mM-1$ nonempty product faces in each
row. The unrestricted inertia of all three graphs remains open.
\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Ground and tag & $(m,t)$ & $M$ & $\Delta=tM$\\
\midrule
$92$, cutoff & $(4{,}296,1{,}728)$ & $32{,}139{,}719{,}038{,}260{,}738{,}763{,}842$ & $55{,}537{,}434{,}498{,}114{,}556{,}583{,}918{,}976$\\
$89$, split  & $(48{,}376,20{,}228)$ & $968{,}543{,}419{,}931{,}695{,}548{,}294$ & $19{,}591{,}696{,}298{,}378{,}337{,}550{,}891{,}032$\\
$89$, cycle  & $(8{,}030,3{,}280)$ & $2{,}727{,}735{,}499{,}580{,}241{,}228{,}837$ & $8{,}946{,}972{,}438{,}623{,}191{,}230{,}585{,}360$\\
\bottomrule
\end{tabular}
\end{center}

\Needspace{10\baselineskip}
\subsection{Invariant matrices and separable cross-blocks}

\begin{theorem}\label{thm:invariant}
Let $|D|=m$, $\Delta(D)=t$, $E=\cutoff{N}{k}$, $1\le k\le N/2$,
and $M=|E|$. Every supported matrix $W$ on $G(D\times E)$ invariant
under simultaneous permutations of the tag ground satisfies
\[
 \nn(W)\ge tM+\max\{0,k(m-2t)-t\}.
\]
\end{theorem}
\begin{proof}
Adjoin a separate $[-1]$ at the all-empty index. For a fixed ordered
base pair and fixed tag ranks $p,q$, a nonzero entry can occur only at
disjoint tags. These ordered tag pairs constitute one orbit, by matching
their two parts and the complement. Denote the common weight by $w$,
allowing zero. On each base fiber take the indicators of ranks
$0,\ldots,k$ and denote their combined span by $V_0$. It is invariant
because the sum from rank $q$ at any rank-$p$ tag is $w\binom{N-p}{q}$.
Let $f(T)=\one_{1\in T}-\one_{2\in T}$, and let $V_1$ be spanned by $f$
times the rank indicators at ranks $1,\ldots,k$ on each fiber. Exchanging
$1,2$ proves orthogonality to $V_0$. Summing $f$ over disjoint rank-$q$
neighbors of $T$ gives $-f(T)\binom{N-p-1}{q-1}$, since an available marker
contributes the indicated number, and an unavailable one contributes
zero. This proves invariance of $V_1$ (at rank zero the sum vanishes).
The third space $(V_0\oplus V_1)^\perp$ is invariant by symmetry.

Let $B_0,B_1$ be the matrices of the restricted \emph{forms} in these
unnormalized bases. Let $B_+$ be the principal block of $B_0$ on positive
ranks. At ranks $p,q\ge1$ the corresponding entries of $B_+,B_1$ are
\[
 w\binom Np\binom{N-p}{q},\qquad
 -2w\binom{N-2}{p-1}\binom{N-p-1}{q-1}.
\]
Indeed $\sum_{|T|=p}f(T)^2=2\binom{N-2}{p-1}$. The second coefficient
divided by the first is $-2pq/(N(N-1))$ before multiplication by $w$.
Thus $B_1$ is congruent to $-B_+$ by the invertible diagonal with
entries $p\sqrt{2/(N(N-1))}$. By restriction,
$\nn(B_0)\ge n_{\le0}(B_1)\ge mk-\nn(B_1)$.

The space of a base $t$-star times all tags projects into itself under
each of the three projections, which act fiber by fiber. Its three
parts have zero form, total dimension $tM$, and dimensions $t(k+1)$
and $tk$ in the first two spaces. The first two nonnegative counts thus
exceed the sum of their star dimensions by at least
$\max\{0,mk-(2k+1)t\}$. The third contributes at least its star
dimension. Adding gives the claim, including singular weights.
\end{proof}

For $(m,t,N,k)=(4296,1728,78,33)$ the excess is
$33\cdot840-1728=25992$. The $80$-face base (counting the empty face) allows empty or either
singleton helper at old ranks at most two on five points, and retains the
empty choice and one helper at larger ranks. The trace formulas give
$m=80$, $t=37$, with helper stars $32,16$. The excess above $37M$ is at
least $6k-37$ for $k\ge7$. For the one-helper and odd two-helper bases,
deletion of an old point injects its star into its complement and misses
a restricted-helper face at the cutoff avoiding that point. Thus $m>2t$
there as well.

A different obstruction applies without tag permutations. At an old
center $v$ let $U$ and $L$ denote the base deletion and link. If
$U\setminus L\ne\varnothing$, every $|L|\times|U|$ matrix $C_D$ has
a nonzero kernel vector $z$. Suppose the full star-to-outside block
factors as $C_D\otimes B_E$, or is its restriction after empty deletion.
For any nonempty tag $T$ it kills $z\otimes e_T$. This vector has zero
all-empty coordinate and its support lies in the star of a point of $T$.
Every supported outside form vanishes there. The block identity
\eqref{eq:block} below forces at least $|L|M+1$ nonnegative eigenvalues.
In each of the three original bases an old trace of size $r$ avoiding
$v$ with a helper choice in $\mathcal A\setminus\mathcal B$ belongs to
$U\setminus L$. The table therefore rules out the separable full
cross-block on all three examples. In the $92$-point base, for example,
a four-point old trace $F$ avoiding $v$ gives a residual chain
$F\cup\{a\}\subsetneq F\cup\{a,b\}$. This also prevents a near-cone
certificate at that center.

\Needspace{10\baselineskip}
\subsection{Support of maximum degree two}

\begin{theorem}\label{thm:degree}
On the $92$-point product, any supported real symmetric matrix whose
nonzero-edge graph has maximum degree at most two satisfies
\[
 \nn(W)\ge\Delta+59{,}066{,}792{,}453{,}978{,}436{,}291{,}594 .
\]
On the $80$-face base with cutoff $k=\lfloor37N/80\rfloor$, every such
matrix exceeds the largest star for $N\ge10000$.
\end{theorem}
\begin{proof}
Let $V=mM-1$ and $S=m\sum_{T\in E}|T|$ be the number of vertices and
total tag incidence. Every support component is a path, a cycle or an
isolated vertex. If it has $u$ vertices, its independence number $a$
is $\lceil u/2\rceil$ on a path and $\lfloor u/2\rfloor$ on a cycle.
Alternating vertices attain the bounds. Pairing consecutive vertices
proves the path upper bound and assigning distinct unchosen successors
proves the cycle upper bound. Thus $a/u\ge1/2$ or $a/u=l/(2l+1)$ for an
integer $l\ge1$. The independent coordinate spaces give $\nn(W)\ge\sum a$
regardless of the weights.

Take consecutive values $r_-<r_+$ of $l/(2l+1)$ and $0\le\beta<N$
such that $k\le(N-\beta)r_++\beta r_-$. The tag incidence $S_C$ of one
component is at most $Na$, since vertices through each tag point are
independent. It is also at most $ku$. For $a/u\le r_-$ the first bound
is at most $(N-\beta)a+\beta r_-u$, and for $a/u\ge r_+$ the latter
expression is at least $ku$. There are no intermediate ratios. Summing
gives
\begin{equation}\label{eq:chord}
 (N-\beta)\nn(W)\ge S-\beta r_- V .
\end{equation}
For $N=78$, take $r_-=2/5$, $r_+=3/7$, $\beta=15$.
Then $63(3/7)+15(2/5)=33$. With
$D_0=tM-m\Delta(E)=11627072011652626866960$, transitivity gives
$S=78(tM-D_0)$. Using $V=4296M-1$ in \eqref{eq:chord} yields
\[
 \nn(W)-tM\ge
 \left\lceil(144M+6-78D_0)/63\right\rceil=59066792453978436291594 .
\]

For the other base take $r_-=6/13$, $r_+=7/15$, $\beta=13N/16$.
The convex combination $(3/16)r_++(13/16)r_-$ equals $37/80$.
For the size $K$ of a uniform tag, including the empty tag, downward
binomial ratios are at most $37/43$. Comparing each level up to $k-a$
to the level $a$ steps higher gives $\PP(k-K\ge a)\le(37/43)^a$.
Summing from $a=1$ bounds $\EE(k-K)$ by $37/6$. Since $k\ge37N/80-1$,
\[
 S/N=80M\,\EE K/N\ge37M-\frac{1720}{3N}M .
\]
Now $\beta r_-/N=3/8$ and $V=80M-1$. Substitution in
\eqref{eq:chord} gives
$\nn(W)-37M\ge(1/3-27520/(9N))M+2>0$ for $N\ge10000$.
The maximum star is $37M$ by \eqref{eq:product} and the tag density
bound $k/N\le37/80$.
\end{proof}

In particular, any tight matrix on LaPierre's $92$-point downset must
break tag-permutation symmetry \emph{and} have some row with at least
three nonzero entries.

\section{Deletion, link and near-cones}\label{sec:link}

The degree obstruction rules out a cycle certificate on the original
$92$-point example. A different way to construct a matrix is to fix a
star and use its zero principal block. Every nonnegative direction
allowed by the star bound is then accounted for. The cross-block
determines where the remaining form must be strictly negative.

For a singleton $v$ let $U=\{B\in\D:v\notin B\}$,
$L=\{A\in U:v+A\in\D\}$ and $R=U\setminus L$, where $v+A=\{v\}\cup A$.
Both $U,L$ are downsets. The star has $d=|L|$ vertices and $R$ is upward
closed within $U$. Write $b$ for the number of nonmaximal members of $U$
in $R$. The \emph{height} of $R$ counts the members of a longest strict
inclusion chain. Use either $U$ or $U^*=U\setminus\{\varnothing\}$ as
outside coordinates. In the former convention the empty diagonal is
allowed. For compactness a matrix restricted to a space always means its
quadratic form in any basis of that space.

\Needspace{6\baselineskip}
\begin{lemma}[Block identity and duality]\label{lem:block}
With the star first, write
\begin{equation}\label{eq:block}
 M=\begin{pmatrix}0&C\\ C^\top&D\end{pmatrix},\qquad
 \nn(M)=d+\nn(D|_{\ker C}).
\end{equation}
Here $C_{A,B}$ and $D_{B,B'}$ can be nonzero only if $A\cap B=\varnothing$
and $B\cap B'=\varnothing$, respectively. A supported $D$ strictly negative
on $\ker C$ exists if and only if the only solution of
\begin{equation}\label{eq:obstruction}
 X\succeq0,\qquad CX=0,\qquad X_{BB'}=0\quad(B\cap B'=\varnothing)
\end{equation}
is zero, including the empty loop when present.
\end{lemma}
\begin{proof}
Let $p=\rank C$. Split off $\ker C^\top$, giving $d-p$ zero squares.
Pair the remaining star space with a complement of $\ker C$.
Its pivot is $\left(\begin{smallmatrix}0&S\\S^\top&H\end{smallmatrix}\right)$
with $S$ invertible. The change $u=S^\top x+Hy/2$ gives the form
$2u^\top y$, with $p$ squares of each sign. Solving a pivot system with
zero first right-hand side gives $y=0$, so the lower right block of
the inverse is zero. The coupling to $\ker C$ uses only this lower
block and its Schur correction vanishes. This proves \eqref{eq:block}
also for empty pivots or kernels.

Let $V$ have orthonormal columns spanning $\ker C$. The case of zero
kernel is immediate. For each allowed outside entry $e$ let $D_e$ be
its symmetric coordinate matrix, with ones in both positions for an
off-diagonal entry. The vectors
\[
 \big(\tr(V^\top D_e VY)\big)_e,\qquad Y\succeq0,\quad \tr Y=1
\]
form a compact convex set. It contains the origin precisely when
\eqref{eq:obstruction} has a nonzero solution, since normalized
solutions are exactly $VYV^\top$ subject to the displayed zeros.
Such an $X$ pairs to zero with every supported $D$, whereas a negative
definite compression pairs strictly negatively with $Y$ by its
spectral decomposition. If the origin is absent, let $h$ be the point
of smallest norm. Differentiating squared distance on a segment to
another point $z$ gives $h\cdot z\ge\|h\|^2>0$. Taking
$D=-\sum_e h_eD_e$ and testing $Y=yy^\top$ for unit $y$ proves strict
negativity on the kernel.
\end{proof}

In the deletion arguments write $J=J_{\mathrm{disj}}$ for the
disjointness matrix, $J_{AB}=\one_{A\cap B=\varnothing}$, and
$C_0=J_{L,U}$. When working on $U^*$ we use $C_0$ for the same matrix
with the empty column deleted. On the full outside space define
\begin{equation}\label{eq:mobius}
 k_T(B)=(-1)^{|T|-|B|}\one_{B\subseteq T},\qquad
 g_T(B)=\one_{T\subseteq B},\qquad
 (Jk_T)(A)=(-1)^{|T|}\one_{T\subseteq A}.
\end{equation}
The last equality sums over all subsets of $T\setminus A$. The columns
$k_T$ form a triangular basis with diagonal one. Restricting $Jk_T$ to
$L$ gives a triangular nonsingular minor at $T\in L$ and zero for $T\in R$.
Consequently $J_{L,L}$ is invertible and $(k_T)_{T\in R}$ is a basis
of $\ker J_{L,U}$. For the kernel on $U^*$, extend a vector by zero
at the empty coordinate. In the expansion $x=\sum_{T\in R}a_Tk_T$
this imposes exactly $\sum_{T\in R}(-1)^{|T|}a_T=0$.
Summing over the subsets of $Q\setminus B$ and $T\cap B$ at
column $B$ gives the row identities
\begin{equation}\label{eq:rows}
 g_Q^\top=\sum_{A\subseteq Q}(-1)^{|A|}J_A,\qquad
 J_T=\sum_{Q\subseteq T}(-1)^{|Q|}g_Q^\top .
\end{equation}

A downset is a \emph{near-cone} at $v$ if every $B\in U$ permits
replacing each $i\in B$ by $v$. This is compression with respect to
one element. Snevily \cite{snevily} proved the star property for
such families. Here the same exchange condition characterizes tight
completion with a prescribed cross-block.

\Needspace{6\baselineskip}
\begin{theorem}[Near-cone characterization]\label{thm:near}
For the fixed cross-block $J_{L,U^*}$, some supported
outside block gives $\nn(M)\le d$ exactly when $\D$ is a near-cone at $v$.
In that case $d=\Delta(\D)$, and an outside block with entries in
$\{0,\pm\frac12,\pm1\}$ suffices. In particular every shifted downset
satisfies Conjecture~I in every rank.
\end{theorem}
\begin{proof}
A failed exchange is exactly a face $S=B\setminus\{i\}\in R$ having
an extension $S+i\in U$. By heredity and upward closure, all exchanges
hold precisely when $R$ is an antichain. With the auxiliary empty face,
let $W$ be diagonal, with $W_{TT}=(-1)^{|T|+1}/2$ on $R$ and zero
elsewhere. Set $D=WJ+JW$ on $U$. It has the stated support and entries,
and its empty diagonal is zero. If $S,T\in R$, the only member of $R$
on the support of $k_T$ is $T$. Thus
$k_T^\top WJk_S=W_{TT}(-1)^{|S|}\one_{S\subseteq T}$.
Adding the transpose gives $-I$ in the kernel basis. By
\eqref{eq:block}, empty deletion and \eqref{eq:star}, the cost is
$d=\Delta(\D)$. A shifted downset satisfies the exchange at its first
point.

Conversely if $S,S+i\in R$, then
\begin{equation}\label{eq:h}
 h_{S,i}=k_{S+i}+k_S\in\ker C_0.
\end{equation}
At subsets of $S$ the terms cancel. The vector has entry one at $S+i$,
and is supported entirely on the $i$-star, so survives empty deletion
and has quadratic value zero for any supported outside block. The block
identity gives cost at least $d+1$.
\end{proof}

\Needspace{6\baselineskip}
\begin{corollary}[Defect bounds]\label{cor:defect}
Write $E_i=\{S\in R:i\notin S,\ S+i\in U\}$ and $b_i=|E_i|$.
For $C=J_{L,U^*}$ the minimum over outside blocks satisfies
\[
 d+\max_i b_i\le \min_D\nn(M)\le d+b ,
\]
with empty maximum zero.
\end{corollary}
\begin{proof}
For fixed $i$, the $b_i$ pairs of indices $(S,S+i)$ in the M\"obius basis
are disjoint. The corresponding vectors \eqref{eq:h} are independent,
all with zero empty coordinate, and their whole span has zero outside
form. For the other inequality use the full $U$ and use the near-cone
diagonal weights only at the maximal members of $R$. Their basis
columns still give a $-I$ restriction of dimension $|R|-b$, so at most
$b$ kernel directions count as nonnegative. Apply \eqref{eq:block} and
delete the empty coordinate.
\end{proof}

The distinction from a clique cover is already unbounded in rank three.
For $n=3q+1$, $q\ge2$, take $\D=\cutoff{n}{3}$. By
Theorem~\ref{thm:near} its inertia is $1+(n-1)+\binom{n-1}2
=(n^2-n+2)/2$. Give each triple weight $1/q$, each pair $1/(2q)$ and
each singleton zero. A disjoint class with $q-j$ triples leaves $3j+1$
points, so has at most $2j$ pairs for $j\ge1$ and no pairs for $j=0$.
Its total weight is at most one. In a fractional clique cover each vertex
is covered to weight at least one. Multiplying the class inequalities
by the covering weights and summing bounds its cost below by
$\binom n3/q+\binom n2/(2q)=n^2/2-n/4$. This exceeds inertia by at
least $n/4-1$, extending the seven-point comparison in \cite{eff}.

\section{Moving kernels and defects in arbitrary rank}\label{sec:defects}

\subsection{What happens to the zero directions?}\label{sec:moving}

A zero value on a vector in \eqref{eq:h} need not give a radical
direction. In fact the natural continuation of the near-cone outside
matrix has a positive semidefinite Schur complement at the unperturbed
cross-block, with at least one positive eigenvalue whenever $b>0$.
A small perturbation at this matrix would therefore leave a positive
direction. We first locate it and then choose different outside weights
that turn the unwanted directions into a radical.

Use the full outside space and write $V=[k_T]_{T\in R}$. Let $E_L$ insert
the $L$ coordinates in $U$ and put $P=E_LJ_{L,L}^{-1}$. Explicitly
$J_{L,L}^{-1}e_A=(-1)^{|A|}\sum_{Q\in L,\ Q\supseteq A}k_Q|_L$,
by summing \eqref{eq:mobius} on each interval $[A,A']$. For analytic
$C=\sum_{a\ge0}\eps^a C_a$ with constant term $C_0=J_{L,U}$ and
$D=\sum_{a\ge0}\eps^aD_a$, a kernel basis with its $R$ coordinates
fixed is
\begin{align}
 V(\eps)&=V-E_L(CE_L)^{-1}CV,\notag\\
 V_0&=V,\qquad V_j=[\eps^j]V(\eps)
       =-P\sum_{a=1}^j C_aV_{j-a}\quad(j\ge1).\label{eq:move}
\end{align}
The square minor stays invertible near zero. Direct multiplication gives $CV(\eps)=0$, and the unchanged $R$ triangle is
invertible. Coefficient comparison gives the recurrence since corrections
are supported on $L$. The same identities hold for formal series.

Write $G=V(\eps)^\top D V(\eps)$ in blocks
$\left(\begin{smallmatrix}A&B\\B^\top&F\end{smallmatrix}\right)$
and put $S=F-B^\top A^{-1}B$ when $A$ is invertible.
Subscripts denote coefficients of $\eps$.

For the maximal-face weights in Corollary~\ref{cor:defect}, split maximal
indices $T$ from nonmaximal $S$ in $R$. Since $k_Q(T)=\one_{Q=T}$ at a
maximal $T$, \eqref{eq:mobius} gives
\[
 A_0=-I,\quad F_0=0,\quad
 (B_0)_{TS}=\tfrac12(-1)^{|T|+|S|+1}\one_{S\subsetneq T},
 \qquad S_0=B_0^\top B_0 .
\]
Every nonmaximal $S$ has a maximal extension. For $b>0$ this gives a
positive direction that persists under all sufficiently small continuous
changes of both blocks, using \eqref{eq:move} for the moving kernel.
For $b=1$ with $m$ extensions the Schur complement is $[m/4]$.

\subsection{An affine-independence criterion}

To make the first variation negative, we first give the unperturbed
compression a genuine radical. The empty coordinate and the isolated
residual faces can be controlled directly by squares. Changing the empty
link row then makes each remaining extension direction visible in its
singleton coordinate.

Let $I=\{i:b_i>0\}$ among the outside points and put
$P_i=\{A\in L:i\notin A,\ A+i\notin U\}$. Removing $i$ from all faces
of $U_i$ gives the $i$-avoiding members of $L$ other than $P_i$, together
with $E_i$. Since $|\D_i|=|L_i|+|U_i|$,
\begin{equation}\label{eq:defcount}
 d-|\D_i|=|P_i|-b_i.
\end{equation}
At a maximum-star center choose $A_i\in P_i$ for $i\in I$.
Every face containing $A_i$ avoids $i$. Let $G$ be the members of $R$
incomparable with every other member, and $H=R\setminus G$. Define
$E(H)$ to have columns $(1,(\one_{i\in T})_i)^\top$ for $T\in H$, with
one coordinate per outside point.

\Needspace{6\baselineskip}
\begin{theorem}[Affine independence]\label{thm:affine}
At a maximum-star center, set $q=\sum_{i\in I}e_{\{i\}}$ and take
\begin{equation}\label{eq:rankone}
 C=C_0+\eps e_{\varnothing}q^\top,\qquad 0<\eps\le1 .
\end{equation}
For rational $\eps$ there is an explicit rational supported $D$ whose
compression is negative semidefinite of nullity
$|H|-\rank E(H)$. In particular affine independence of the incidence
vectors of $H$ implies Conjecture~I.
\end{theorem}
\begin{proof}
Below $e_i$ on the outside means $e_{\{i\}}$. For $x\in\ker C$ put
$s=q^\top x$. By \eqref{eq:rows}, $g_Q^\top x=-\eps s$ for every $Q\in L$,
as the empty row is the only changed row. Each $T\in G$ is maximal and
all its proper subsets belong to $L$. Thus $g_T^\top x=x_T$, and summing
the second identity in \eqref{eq:rows} gives
$J_Tx=(-1)^{|T|}(x_T+\eps s)$.

For $i\in I$ put $u_i=g_{A_i}+\eps(q-e_i)$. It vanishes on faces
containing $i$, and $u_i^\top x=-\eps x_i$. For $i\notin I$ let
$\mathcal T_i=\{A:i\notin A,\ A+i\in U\}$ and set
\[
 f_i=\sum_{A\in\mathcal T_i}(-1)^{|A|}g_A,\qquad
 a_i=\sum_{A\in\mathcal T_i}(-1)^{|A|},\qquad
 u_i=f_i-e_i+\eps a_iq .
\]
Every $A\in\mathcal T_i$ lies in $L$, since $b_i=0$. On a face $B$
containing $i$, the contributions to $f_i(B)$ sum over the subsets of
$B\setminus\{i\}$, giving $\one_{B=\{i\}}$, and $q(B)=0$. Hence $u_i$
again vanishes there and now $u_i^\top x=-x_i$.

Write $u\odot w=(uw^\top+wu^\top)/2$, $g=|G|$, $m=|I|$ and
$\gamma=1+gm$. Take
\begin{align}
 D={}&-e_\varnothing e_\varnothing^\top+
     \sum_{T\in G}(-1)^{|T|+1}e_T\odot J_T^\top \notag\\
 &+\gamma\sum_{i\in I}e_i\odot u_i+\sum_{i\notin I}e_i\odot u_i .
 \label{eq:affineD}
\end{align}
All terms respect disjointness. On the kernel the quadratic form is
\begin{align}
 -x_\varnothing^2-\sum_{T\in G}(x_T+\eps s/2)^2
 -\sum_{i\notin I}x_i^2-\gamma\eps\sum_{i\in I}x_i^2
 +g\eps^2s^2/4 .\label{eq:squares}
\end{align}
Since $s^2\le m\sum_{i\in I}x_i^2$ and $\gamma-gm\eps/4>0$, the precise
radical is given by vanishing of $x_\varnothing$, all $x_i$, and the
$x_T$ for $T\in G$. On this space $s=0$, so $C_0x=0$. Parametrize by
the M\"obius basis as
\begin{equation}\label{eq:radical}
 x_B=(-1)^{|B|}\sum_{T\in R,\ T\supseteq B}t_T .
\end{equation}
Maximality forces $t_T=0$ on $G$. The remaining empty and singleton
equations are exactly $E(H)t_H=0$. Conversely any such $t_H$ gives a
vector in the radical by \eqref{eq:radical}. This proves the nullity
formula, and \eqref{eq:block} proves tightness when it is zero.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[One defect in every rank]\label{thm:one}
Suppose $b(v)=1$ at some point $v$, where $b(v)$ counts the
nonmaximal members of its deletion outside its link. Then
$\Iner(G(\D))=\Delta(\D)$. At \emph{every} maximum-star center $w$,
the blocks \eqref{eq:rankone} and \eqref{eq:affineD} formed at $w$
give a tight matrix for every rational $0<\eps\le1$. If $|\D_v|<\Delta(\D)$,
then $\D$ is a near-cone at every such $w$.
\end{theorem}
\begin{proof}[Proof of the inertia assertion and the case $w=v$]
At $v$ let $S$ be the sole nonmaximal residual face. All its strict
extensions are of the form $S+i$ and are maximal, since two added
points would give another nonmaximal residual face. Thus
$H=\{S\}\cup\{S+i:i\in I\}$. Subtracting the column of $S$ from the
other columns of $E(H)$ gives distinct unit vectors below the first
row. The column of $S$ has first entry one. If $v$ is maximum,
Theorem~\ref{thm:affine} applies. Otherwise \eqref{eq:defcount} and
$b_i\le1$ give $\Delta=d+1$, so Corollary~\ref{cor:defect} already
gives equality at cost $d+1$.

This proves the inertia assertion and covers $w=v$. We prove the
change of center just after the connected case below.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Changing the center and treating several defects}

\begin{corollary}\label{cor:path}
At a maximum star, join two members of $H$ when one is an immediate
one-point extension of the other and label the edge by the added point.
If this graph is connected and its edge labels are distinct,
\eqref{eq:rankone} certifies Conjecture~I.
\end{corollary}
\begin{proof}
Along each edge the affine columns differ by a signed unit vector with
zero first entry. The differences along a spanning tree are independent,
and a root column adds another independent vector by its first entry.
These $|H|$ vectors lie in the column space of $E(H)$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:one}]
Fix $v$ with $b(v)=1$, let $S$ be its unique defect, and
choose any maximum center $w\ne v$.
On the ground with $v,w$ removed, let $U'$ consist of all faces there
and put
\[
 S_v=\{A\in U':A+v\in\D\},\qquad S_w=\{A\in U':A+w\in\D\},
 \qquad P=\{A\in U':A+v+w\in\D\}.
\]
The two star sizes are $|S_v|+|P|$ and $|S_w|+|P|$, hence
$|S_w|\ge|S_v|$. Relabel $v$ as $w$ in the residual at $w$ to compare
the two residuals on a common ground. They become
\[
 \begin{aligned}
 R_v&=(U'\setminus S_v)\cup\big(w+(S_w\setminus P)\big),\\
 R'_w&=(U'\setminus S_w)\cup\big(w+(S_v\setminus P)\big).
 \end{aligned}
\]
Each $A\in S_w\setminus S_v$ gives the comparable pair $A,A+w$ in
$R_v$, so $|S_w\setminus S_v|\le1$. If this difference is empty,
$S_v=S_w$ and the residuals agree. Hence $b(w)=1$ and
the first part of the proof applies at $w$. Otherwise
$S_w\setminus S_v=\{S\}$.
The common part $\mathcal A=R_v\setminus\{S,S+w\}$ is an antichain.
If $S_v\setminus S_w$ is empty, then $R'_w=\mathcal A$, so $w$ is a
near-cone center by Theorem~\ref{thm:near}. This includes every case
in which $|\D_v|<\Delta$. At $w$ we have $I=\varnothing$ and $q=0$, so
\eqref{eq:rankone} reduces to the unperturbed $C_0$.
Theorem~\ref{thm:affine} applies with $H=\varnothing$.

In the remaining case $S_v\setminus S_w=\{T\}$ and
$R'_w=\mathcal A\cup\{T,T+w\}$. Since $T\in S_v$, no member of
$\mathcal A$ avoiding $w$ is contained in $T$. Since $T\notin S_w$,
no member of $\mathcal A$ containing $w$ contains $T$. Thus all
comparisons besides $T\subset T+w$ go up from $T$ to a face avoiding
$w$, or up to $T+w$ from a face containing $w$. Each changes just one
point, as any intermediate face would be residual and would give a
comparable pair in $\mathcal A$. The first group adds distinct
points outside $T$ other than $w$, the second adds distinct points
of $T$, and the central edge adds $w$. After deleting isolated
faces we have a tree with distinct edge labels. Corollary~\ref{cor:path}
and Theorem~\ref{thm:affine} prove the claim at $w$.
\end{proof}

\paragraph{The first variation at the defective center.}
When $b(v)=1$ and $v$ is maximum, we may omit the last sum of
\eqref{eq:affineD}. On $\ker C$ the entries
$x_\varnothing,(x_T)_{T\in G},(x_i)_{i\in I}$ are independent
coordinates, even at $\eps=0$. Indeed, if they vanish then $s=0$
and \eqref{eq:radical} applies. The root-column subtraction above,
restricted to the empty row and the rows $I$, forces the remaining
coefficients to vanish. There are $1+g+m=|R|$ coordinates and
$\dim\ker C\ge |U|-d=|R|$, giving the assertion. The leading block
of the reduced form is $-I_{1+g}$, its coupling is
$-(\eps/2)(0,1,\ldots,1)^\top\one_m^\top$, and the last block is
$-\gamma\eps I_m$. The exact Schur complement is
\begin{equation}\label{eq:oneschur}
 -\gamma\eps I_m+(g\eps^2/4)\one_m\one_m^\top .
\end{equation}
Its largest eigenvalue is $-\gamma\eps+gm\eps^2/4<0$ for
$0<\eps\le1$. At zero the radical has basis $(h_{S,i})_{i\in I}$, since
their singleton coordinates in $I$ are $(-1)^{|S|}$ times distinct
unit vectors and the other listed coordinates vanish. Thus the
first variation is strictly negative on the radical. In the fixed-$R$
coordinates of \eqref{eq:move}, put $\ell=Pe_\varnothing$. The exact
moving basis near zero is $V-\eps\ell q^\top V/(1+\eps q^\top\ell)$,
as one sees by multiplication. Its $R$ coordinates agree with those
of $V$ since $\ell$ is supported on $L$.

For example, remove just $012,345,346$ from the full rank-three downset
on $0,\ldots,6$. Every point loses at least one triple, and $0$ loses
just one, giving $\Delta=21$. At $0$ the only defect is $12$ and it has
four extensions. One may take $A_3,A_4,A_5,A_6=45,35,34,34$.
Here $g=14$, and \eqref{eq:oneschur} is
$-57\eps I_4+(7/2)\eps^2\one_4\one_4^\top$, whereas the original
maximal-face weights had Schur scalar $1$. For a defective singleton,
take facets $12,02,03$ at $v=0$. The residual is $1,12$, and $I=\{2\}$.
The maximum star has size three. The two pivots of the negative
compression of \eqref{eq:affineD} at $\eps=1/2$ are $2,7/2$.

\paragraph{Paths with many defects.}
For $s\ge2$ take $2s$ distinct points
$a_1,\ldots,a_s,b_1,\ldots,b_s$ and put
\[
 S_j=\{b_1,\ldots,b_j,a_{j+1},\ldots,a_s\}\quad(0\le j\le s),
 \qquad T_j=S_{j-1}+b_j=S_j+a_j\quad(1\le j\le s).
\]
Let $U$ be generated by the $T_j$ and remove all $S_j,T_j$ to form $L$.
Indeed $S_j\subset T_k$ exactly for $k=j,j+1$ in range, so $L$ is a
downset and $H$ is a path with distinct labels and $s+1$ defects. If
necessary adjoin $|U|+|L|$ fresh isolated singletons to both $U$ and $L$
before adjoining the star $v+L$. The old outside stars do not grow,
each new point has star two, and $v$ becomes maximum.

On seven points take all lower faces (ranks at most two), every $0+P$
for outside pairs $P$ except $15,23,35$, and all outside triples avoiding
these three pairs as subsets, together with $135,235$. Of the twenty
outside triples, the three forbidden pairs each exclude four, and the
two overlaps are $135,235$. Thus ten triples are clean. The nonisolated
residual is the path $15,135,35,235,23$ with edge labels $3,1,2,5$.
For an outside point $i$ with $k_i$ forbidden partners, the clean
triples through it number $\binom{5-k_i}{2}$ minus the forbidden pairs
among its allowed partners. Adding the two extra triples when incident,
the $5-k_i$ link triples through $i$, and seven lower faces gives stars
$19,17,17,15,19,15,19$ in point order. So $\Delta=19$ and
Corollary~\ref{cor:path} applies.

\Needspace{6\baselineskip}
\begin{theorem}[Two defects without a repeated label]\label{thm:two}
At a maximum-star center, if $b=2$ and $\max_i b_i\le1$, then
Conjecture~I holds.
\end{theorem}
\begin{proof}
A chain of three residual faces would give $S,S+i,S+j,S+i+j\in R$,
with the first three nonmaximal, by refining inclusions inside $U$.
Thus the two nonmaximal faces extend immediately to maxima. All edge
labels are distinct. If $H$ is connected, apply Corollary~\ref{cor:path}.
Otherwise the two components have roots $S,P$ with extensions $S+i$,
$i\in I_S$, and $P+j$, $j\in I_P$, where $I_S,I_P$ are disjoint.
The roots are incomparable. The independent edge differences together
with one root column give rank at least $|H|-1$. It suffices by
Theorem~\ref{thm:affine} to repair a one-dimensional radical.

In a nonzero affine dependence the component totals sum to zero and
cannot both vanish, since the edge differences are independent.
Normalize them to $1,-1$ on the $S,P$ components. The difference of the
root incidence vectors is then supported on $I_S\cup I_P$. Since $I_S$
avoids $S$ and $I_P$ avoids $P$, we have $P\setminus S\subseteq I_S$
and $S\setminus P\subseteq I_P$. Each difference has at least two
points. For instance if $P\setminus S=\{i\}$, then $P\subseteq S+i$,
which connects the two roots through a residual chain, a contradiction.
Choose pairs $B\subseteq P\setminus S$ and $B'\subseteq S\setminus P$.
In \eqref{eq:radical} the entire $P$ component contains $B$ and no face
in the $S$ component does, giving $x_B=-1$ for the normalized radical
vector. Likewise $x_{B'}=1$. Thus $D'=e_B\odot e_{B'}$ is supported
and strictly negative there. Fix $\eps=1/2$. On a complement of the
radical \eqref{eq:affineD} is negative definite. Adding $\delta D'$ gives
a last diagonal entry $-\delta$ and coupling $O(\delta)$, with the
inverse complementary block bounded as $\delta\to0$. Completing squares
changes that last entry by $O(\delta^2)$. Thus small positive
$\delta$ works, and exact testing at $1,1/2,1/4,\ldots$ terminates.
\end{proof}

On $0,\ldots,5$ take all lower faces, all $0+P$ except $012,034$, and
the four outside triples on $1234$. At $v=0$ the two defects $12,34$
have disjoint extension-label sets $\{3,4\},\{1,2\}$. The center has
six lower faces and eight triples, and the other stars have sizes
$12,12,12,12,10$. The affine matrix has rank five on six columns.
The repair $e_{12}\odot e_{34}$ works with coefficient one, as witnessed
by the rational pivots in Section~\ref{sec:checks}.

\paragraph{Second-order terms.}
For other choices of weights, \eqref{eq:move} also gives a short
test when the first variation vanishes. In the notation of
Section~\ref{sec:moving}, suppose $A_0$ is invertible and write $T=A^{-1}$.
Multiplication of the series for $G$, $AT$ and $S$ gives
\[
 \begin{aligned}
 G_j&=\sum_{a+b+c=j}V_a^\top D_b V_c,\qquad
 T_0=A_0^{-1},\qquad T_j=-T_0\sum_{k=1}^j A_kT_{j-k},\\
 S_j&=F_j-\sum_{a+b+c=j}B_a^\top T_bB_c
 \qquad(j=1,2).
 \end{aligned}
\]
In particular, if $A_0=-I$ and $B_0=0$, then $S_1=F_1$ and
$S_2=F_2+B_1^\top B_1$. Thus coupling to the negative block can
only increase the second variation on the radical.

\section{Inserting outside faces}\label{sec:insert}

An old certificate already controls the directions in its old kernel.
Appending faces introduces coordinates on which that strict inequality
says nothing. A row combination of the old cross-block can couple a new
coordinate to the old ones with a prescribed sign on the enlarged kernel.
Independence of these combinations controls several new coordinates
simultaneously, even when the new faces contain one another.

\Needspace{6\baselineskip}
\begin{theorem}[Row insertion]\label{thm:insert}
Keep $v+L$ fixed. Suppose $C_*,D_*$ are rational supported blocks on
$(v+L)\cup U_0$, where $D_*|_{\ker C_*}\prec0$. Append outside faces
$\HH$ to obtain the desired downset. For each $T\in\HH$ choose
$z_T\in\Q^L$ satisfying
\[
 z_T(A)=0\quad(A\cap T\ne\varnothing),\qquad
 (C_*^\top z_T)(B)=0\quad(B\in U_0,\ B\cap T\ne\varnothing).
\]
If the $z_T$ are independent, some $\gamma\in\{1,2,4,\ldots\}$ makes
the following blocks tight.
\begin{equation}\label{eq:insert}
 Z=[z_T]_{T\in\HH},\qquad C=[C_*\ \ Z],\qquad
 D=\begin{pmatrix}D_*&\gamma C_*^\top Z\\
             \gamma Z^\top C_*&0\end{pmatrix}.
\end{equation}
\end{theorem}
\begin{proof}
The two conditions enforce the new supports. For $(x,y)\in\ker C$ the
identity $C_*x=-Zy$ turns the outside form into
$x^\top D_*x-2\gamma\|Zy\|^2$. Split off the subspace
$\{(x,0):x\in\ker C_*\}$ and take a rational complement in $\ker C$.
On the first block the form is fixed and strictly negative. On the
complement projection to $y$ is injective, so $\|Zy\|^2$ is positive
definite. The coupling is independent of $\gamma$. The Schur complement
is a fixed form minus $2\gamma$ times a positive definite form, hence is
negative definite for all sufficiently large $\gamma$, by compactness
of the unit sphere. The same argument works with either space zero.
Test successive positive pivots of the negative compression in any
rational basis at $\gamma=1,2,4,\ldots$. Completion of squares gives an
exact test, which must terminate. Equation~\eqref{eq:block} and the
surviving star finish the proof.
\end{proof}

\Needspace{6\baselineskip}
\begin{corollary}[Antichain witnesses]\label{cor:insert}
Let the old deletion $U_0\supseteq L$ be a downset with
$R_0=U_0\setminus L$ an antichain. It suffices to assign the new faces
distinct $A_T\in L$ disjoint from $T$ for which $A_T+i\notin U_0$ for
all $i\in T$. There is no restriction on the final residual height.
\end{corollary}
\begin{proof}
Use the near-cone blocks and $z_T=k_{A_T}|_L$. The support of $z_T$
avoids $T$. By the subset sum in \eqref{eq:mobius},
$(C_*^\top z_T)(B)=(-1)^{|A_T|}\one_{A_T\subseteq B}$. A contributing
old face meeting $T$ at $i$ would contain $A_T+i$. The triangular
basis on $L$ gives independence, so Theorem~\ref{thm:insert} applies.
\end{proof}

For instance, a simplex on $W$ in the link, disjoint from all new faces
and with no outside pair $wi$ in $U_0$ for $w\in W$, $i\in\bigcup\HH$,
supplies all $2^{|W|}-1$ nonempty subsets as distinct potential witnesses.
For a prescribed height $h\ge2$, take $U=2^X\cup2^W$, $L=2^W$ on
disjoint $h$-sets $X,W$. Keep the singletons of $X$ in $U_0$ and
insert the $2^h-h-1$ larger faces of $X$ using such witnesses.
The resulting residual has height $h$.

For a family with repeated labels, take $q\ge2$ and use outside points
$x,y,i_1,\ldots,i_q$ and such a
disjoint simplex with $2^{|W|}-1\ge2q$. Generate $U$ by $W$ and the
pairs $xi_j,yi_j$, with $L=2^W\cup\{\{i_j\}:1\le j\le q\}$. Exactly
$x,y$ are nonmaximal residual faces, and each $i_j$ extends both.
Removing all $2q$ pairs leaves an antichain residual. Insert them using
distinct nonempty subsets of $W$ in Corollary~\ref{cor:insert}. This
certifies two defects with arbitrarily many repeated extension directions.

\subsection{A facet formula and its height condition}

Choose distinct facets $A_T$ of $L$ with $A_T\cap T=\varnothing$.
Under this disjointness assumption, the condition $A_T+i\notin U$
for every $i\in T$ is equivalent to requiring $A_T\cup S\in L$
whenever $S\subseteq T$ and $A_T\cup S\in U$. Indeed, a nonempty
$S$ in the latter condition would strictly extend a facet in $L$,
and if $A_T\cup S\in U$ then $A_T+i\in U$ for every $i\in S$.
Thus only $S=\varnothing$ contributes to
$\sum_{S\subseteq T,\ A_T\cup S\in U}(-1)^{|S|}=1$.
Every face containing $A_T$ avoids $T$. Here the condition is on
the final deletion $U$ because the following update also uses the new
columns. On \emph{all} outside columns consider the modification
\begin{equation}\label{eq:facet}
 C=J_{L,U}+\sum_{T\in\HH}e_{A_T}e_T^\top .
\end{equation}
It has entries in $\{0,1,2\}$. On its kernel, \eqref{eq:rows} gives
$g_{A_T}^\top x=(-1)^{|A_T|+1}x_T$, since the distinct assigned facets
cannot contain each other and $J_{A_T}x=-x_T$. If $U_0=U\setminus\HH$
is a downset containing $L$ with antichain residual, extend its near-cone
$D_*$ by zero and add the supported matrix
\[
 2\gamma\sum_{T\in\HH}(-1)^{|A_T|}e_T\odot g_{A_T}.
\]
Its contribution on the kernel is $-2\gamma\sum_{T\in\HH}x_T^2$. At
$x_{\HH}=0$ the old block is strictly negative, so the complement and
Schur argument in Theorem~\ref{thm:insert} proves success for large
$\gamma$. At residual height at most two, take for $\HH$ all tops strictly
above defects. Removing them leaves a downset with antichain residual,
proving the facet formula whenever the stated matching exists. On the
four-cycle family of Proposition~\ref{prop:cycle} the matching is
\[
 125\mapsto36,\quad 235\mapsto46,\quad 345\mapsto16,\quad145\mapsto26 .
\]
No outside triple contains any of the four link facets. At $\gamma=1$
the successive pivots of the negative compression, in the coordinate
order of Section~\ref{sec:checks}, are
$1,1,1,1,3/2,3/2,4/3,4/3$. Their signs certify strict negativity.

At height three take $U=2^{123}\cup\{4,5,6\}$ with the last three faces
singletons, $L=\{\varnothing,4,5,6\}$ and $v=0$. The center and the
points $1,2,3$ have star size four, and the others two. The only maximal
face above a defect is $123$, with compatible facet $4$. Updating just
that column in \eqref{eq:facet} leaves the columns $12$ and $2$ identical.
Their difference is a kernel vector supported on the $2$-star. Thus no
outside block succeeds for this $C$. Yet the following four disjoint
classes partition the nonempty faces.
\[
 (1,23,0,4,5,6),\qquad (2,13,04),\qquad (3,12,05),\qquad (123,06).
\]
In general a clique class of size $a$ has supported adjacency block
$\one\one^\top-I_a$, with eigenvalue $a-1$ on constants and $-1$ on
their orthogonal complement. It costs one nonnegative eigenvalue even
for $a=1$. Thus these classes certify the star. For a positive
multi-layer example replace the isolated leaves by the simplex $456$
and set $L=2^{456}$, $U=2^{123}\cup2^{456}$. Insert $12,13,23,123$
with witnesses $4,5,6,45$ respectively. The old residual consists of
three singletons. For \eqref{eq:insert} at $\gamma=1$, the pivots
after sign reversal are $1,1,1,61/4,100/61,39/25,14/39$.

\Needspace{10\baselineskip}
\subsection{Deletion and insertion of a nonneighbor star}

\begin{proposition}\label{prop:nonneighbor}
Let $v$ be maximum and $w$ a singleton with $\{v,w\}\notin\D$. Write
$\D_0$ for the deletion of $w$ and use the auxiliary empty coordinate.
Conjecture~I holds on $\D$ if and only if $\D_0$ admits a nonsingular
tight $M_0$ and a matrix $Q$ with rows indexed by $w+B\in\D_w$ and
columns indexed by $A\in\D_0$, satisfying $Q_{w+B,A}=0$ whenever
$A\cap B\ne\varnothing$, such that
\begin{equation}\label{eq:nonneighbor}
 QM_0^{-1}Q^\top\succ0.
\end{equation}
\end{proposition}
\begin{proof}
Both target stars have size $d$ since the $v$-star survives in full.
The new faces all meet at $w$. Completing squares in
$\left(\begin{smallmatrix}M_0&Q^\top\\ Q&0\end{smallmatrix}\right)$
splits off $-QM_0^{-1}Q^\top$, proving sufficiency. If the coordinate space
allowed for every new row contains a subspace of dimension $|\D_w|$
on which $M_0^{-1}$ is positive definite, a basis of that subspace
can serve as the rows of $Q$. In general the rows have different
allowed supports.

Conversely take a tight matrix, adjoining $[-1]$ if necessary. Its
old principal block is tight by restriction and the surviving star.
Add $tJ_{L,L}$ to the old square cross-block from $v+L$ to $L$ and its
transpose in the opposite block. These coordinates are old since $v,w$
are nonneighbors. Small $t$ preserve all formerly strictly negative
eigenvalues of both matrices as strictly negative, so both stay tight.
The determinant of the perturbed minor is a polynomial with nonzero
leading coefficient $\det J_{L,L}$. Choose a small $t$ for which it
is nonzero. The hyperbolic pivot in \eqref{eq:block} gives $d$ strictly
positive eigenvalues of the old block. Tightness makes this block
nonsingular. The same completion of squares now forces
\eqref{eq:nonneighbor}.
\end{proof}

For a fixed tight clique partition of the deletion, join a new face to
an old class when it avoids every member. A matching covering all new
faces is necessary and sufficient for insertion into these classes, since at most one face through $w$
can enter any class.
For an eight-point example take all lower faces on $0,\ldots,6$ and the
fifteen triples through $0$. The seven classes indexed by $a\bmod7$
consist of singleton $a$ and the pairs $\{a-j,a+j\}$, $1\le j\le3$.
Each pair occurs at its unique midpoint and each class is disjoint.
Give each triple a fresh class, and add faces $w,w1,w2,w12$ at a new
point $w$. They enter the classes of $034,035,036,045$, respectively.
The $47$ nonempty faces have a tight partition into $22$ classes.
At $v=0$ the residual is $w,w1,w2,w12$, of height three, with
$b_1=b_2=2$.

\Needspace{14\baselineskip}
\section{Restrictions on perturbing the cross-block}\label{sec:pertbar}

\subsection{A rank bound at every scale}

\begin{proposition}\label{prop:pertrank}
At a maximum star every successful $C=C_0+P$ satisfies, for every $i$,
\[
 \rank\bigl(P|_{\spn\{h_{S,i}:S\in E_i\}}\bigr)=b_i .
\]
This holds in both empty-face conventions. Rank three and residual height
two already allow unbounded required rank at a unique maximum star.
\end{proposition}
\begin{proof}
The $b_i$ independent vectors from \eqref{eq:h} are in $\ker C_0$,
vanish at the empty coordinate, and span a subspace supported on the
$i$-star. A nonzero combination killed by $P$ would lie in $\ker C$
with zero outside value, contradicting \eqref{eq:block}.

For $k\ge3$ take outside points $i,a_j,b_j$ with $j$ modulo $k$ on the
$a$'s and $b$'s. Include all lower faces on this ground together with $v$,
all $v$-triples except $va_jb_j$, and precisely the outside triples
$ia_jb_j$. The residual consists of $k$ pairs $a_jb_j$ and their
extensions by $i$, so $b_i=k$. There are $\binom{2k+1}{2}-k=2k^2$
triples through $v$, $3k$ through $i$, and $2k$ through each $a_j,b_j$.
Lower-layer counts agree, so $v$ is uniquely maximum.

For a tight partition, label the $2k+2$ points by $\infty$ and the
residues modulo $2k+1$. For each $t$ the pairs $\{\infty,t\}$ and
$\{t-j,t+j\}$, $1\le j\le k$, match the entire ground. Every finite
pair occurs at its midpoint. All singletons form another class, making
$2k+2$ lower classes. Give each $v$-triple its own class and place
$ia_jb_j$ with $va_{j+1}b_{j+2}$. These partners are present, distinct
and disjoint from their assigned triples. Each class meets the $v$-star
once, proving tightness by the clique spectrum.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[Four-cycle barrier]\label{prop:cycle}
There is a rank-three downset with $43$ nonempty faces, residual height
two and a unique largest star of size $18$. No cross-block of the form
\mbox{$C_{A,B}=w_{A,|B|}\one_{A\cap B=\varnothing}$} admits a tight completion.
The family has a tight $18$-class partition, and an asymmetric change
to the singleton-row, triple-column block alone suffices for tightness.
\end{proposition}
\begin{proof}
On $0,\ldots,6$ take all lower faces, the triples $0+P$ except at the
four pairs $12,23,34,14$, and exactly the outside triples
$125,235,345,145$. At $v=0$ the residual consists of the four excluded
link pairs and their four extensions. Of the triples, $11$ contain zero,
$5+4$ contain $5$, $5+0$ contain $6$, and $3+2$ contain any of
$1,2,3,4$. Adding seven lower faces per point proves the star claim.

Consider $x=e_{125}-e_{235}+e_{345}-e_{145}$. Rows through $5$ vanish on
all four columns. Every remaining link row $A$ contains none of the
missing pairs $P$, so $\one_{A\cap P=\varnothing}=1-|A\cap P|$.
The alternating signs on $12,23,34,14$ sum to zero and have signed degree
zero at each point. The common factor $w_{A,3}$ therefore gives $Cx=0$
for all choices of weights. All four faces contain $5$, so
\eqref{eq:block} rules out tightness. Arbitrary changes confined to pair
columns of $C_0$ leave the same vector in its kernel.

Take the seven midpoint classes of lower faces from
Proposition~\ref{prop:nonneighbor}'s example. Give each $0+P$ a class,
placing $125,235,345,145$ with $036,046,016,026$, respectively. This
partitions all $7+21+11+4=43$ faces and costs $18$. For the asymmetric
$(1,3)$ assertion the explicit point-star minors, cross minor and three
independent equations in Table~\ref{tab:minors} certify the claim by
Theorem~\ref{thm:generic}.
\end{proof}

\subsection{Two perturbations of the same size block}

The four-cycle vector cannot be moved by changing a pair column. There
is a different obstruction when pair columns \emph{can} affect the
offending star. A uniform change can leave a kernel vector whose
coordinates move with the parameter. The next example isolates the
effect of allowing the individual entries of the same block to vary.

\Needspace{6\baselineskip}
\begin{theorem}\label{thm:52}
On $0,\ldots,6$ let $\D_{52}$ contain the full lower layers, the triples
$0+P$ for all outside pairs except $15,23,35$, and the twelve outside
triples
\[
 126,\ 135,\ 145,\ 146,\ 156,\ 234,\ 235,\ 245,\ 246,\ 256,\ 346,\ 456 .
\]
This downset has inertia $19$. At $v=0$ the uniform perturbation
$C(\eps)=C_0+\eps P$, $P_{A,B}=\one_{|A|=1,\ |B|=2}J_{AB}$, fails for
every real $\eps$. An explicit asymmetric perturbation of the same
$(1,2)$ block attains $19$ with a rational outside matrix.
\end{theorem}
\begin{proof}
There are $7+21+12+12=52$ nonempty faces. The triple degrees are
$12,9,10,7,12,10,12$, so the stars have sizes $19,16,17,14,19,17,19$.
At zero the defects $15,23,35$ have extension labels $\{3,4,6\}$,
$\{4,5\}$, $\{1,2\}$, respectively.

\Needspace{12\baselineskip}
The nineteen classes are listed below, each in parentheses.
\begin{center}
\begin{tabular}{@{}lll@{}}
$(0,146,235)$     & $(014,256)$   & $(016,34,2)$\\
$(01,246,35)$     & $(024,156)$   & $(026,135,4)$\\
$(02,346,15)$     & $(034,56,12)$ & $(036,45)$\\
$(012,456,3)$     & $(05,234,16)$ & $(046)$\\
$(03,46,25,1)$    & $(025,36,14)$ & $(056,24)$\\
$(013,245,6)$     & $(045,26,13)$ & \\
$(04,126,5)$      & $(06,145,23)$ & \\
\end{tabular}
\end{center}
Each class has disjoint members and a different first face through zero.
The other entries exhaust the six singletons, fifteen pairs and the
listed twelve outside triples, once each. The clique matrix attains $19$.

Define two vectors supported on the $4$-star by
\begin{align*}
 x_0&=e_{24}+e_{34}-e_{14}-e_{45}+e_{145}-e_{234},\\
 x_1&=e_{146}-e_{246}-e_{346}+e_{456}.
\end{align*}
Here $x_0=h_{15,4}-h_{23,4}$, so $C_0x_0=0$ by \eqref{eq:h}.
Also $Px_1=0$. Put $c_1=c_5=1$, $c_2=c_3=-1$, and $c_j=0$ elsewhere.
The pair part of $x_0$ is $-\sum_j c_j e_{4j}$ and
$x_1=\sum_j c_j e_{46j}$, summing over the four nonzero coefficients.
Their total coefficient is zero. Therefore the $A$ rows of $C_0x_1$ and
$Px_0$ are respectively
\[
 -\one_{A\cap\{4,6\}=\varnothing}\sum_{j\in A}c_j,\qquad
 \one_{|A|=1,\ 4\notin A}\sum_{j\in A}c_j .
\]
They cancel on the empty and singleton rows, including $A=\{6\}$. On
pair rows meeting $4$ or $6$ both vanish. The remaining link pairs are
$12,13,25$, each with coefficient sum zero. This proves the polynomial
identity $C(\eps)(x_0+\eps x_1)=0$. The coefficient at $24$ is always
one, and the support remains inside the $4$-star. Every supported
outside block has zero value on it, forcing cost at least $20$ even
after empty deletion.

For the asymmetric change we prove a stronger statement than
the absence of a nonzero positive semidefinite obstruction. The
linear equations in \eqref{eq:obstruction} will force every
symmetric solution to vanish. This lets us work over a finite field.
Encode a face $S$ by $\sum_{i\in S}2^i$.
Index $L$ and $U^*$ separately in increasing code order, starting at
zero. Fix the integer matrix
\begin{equation}\label{eq:modmatrix}
 \widehat C_{jk}=
 \begin{cases}
  2^{(j+1)(k+1)}\bmod 101
       &\text{at disjoint positions in the chosen size block},\\
  J_{jk}&\text{elsewhere},
 \end{cases}
\end{equation}
using the least nonnegative residue. Here choose $(1,2)$. On each outside
point-star in order $1,\ldots,6$, the full-column minors are
$94,39,90,99,7,41$ modulo $101$. For any symmetric solution $X$ of the
homogeneous equations in \eqref{eq:obstruction}, the column at singleton
$i$ is supported on its point-star. Thus these six columns and rows
vanish. The remaining $19\times27$ cross matrix has row rank $19$, with
minor $85$. In its $8$-dimensional kernel the $84$ disjoint-pair
equations have rank $36$ on $36$ symmetric entries, with minor $43$.
The matrix entries and the signed pivot rule for all these minors are
given in Section~\ref{sec:genericproof}. They imply $X=0$ over the reals.

For clarity, an exact outside matrix on all $33$ loopless outside
coordinates is given by the following formula. Take the rational kernel
basis $V$ of the full $\widehat C$ with identity on its free coordinates
in increasing order. Its dimension is $33-19=14$. For unordered disjoint
outside pairs $e$ let $D_e$ have ones in the two symmetric positions.
Form the matrix $A$ with columns $\vech(V^\top D_eV)$, where $\vech$
lists the upper triangle in lexicographic order. Then
\begin{equation}\label{eq:rationalD}
 d=A^\top(AA^\top)^{-1}\vech(-I),\qquad D_{\rm out}=\sum_e d_eD_e .
\end{equation}
Indeed any nonzero functional annihilating the columns would be trace
pairing with a nonzero symmetric $Z$ (halve its off-diagonal coefficients).
Then $VZV^\top$ would be a nonzero symmetric solution, using a left
inverse of $V$. Hence $A$ has full row rank. Formula~\eqref{eq:rationalD}
is rational, respects support and gives $V^\top D_{\rm out}V=-I_{14}$.
This proves the asymmetric assertion by \eqref{eq:block}.
\end{proof}

\section{The geometry of positive semidefinite obstructions}\label{sec:geometry}

We work on loopless outside columns. If $X=YY^\top\succeq0$ has rank $r$
and $Y$ has $r$ columns, denote its row at $B$ by $y_B^\top$. A right
inverse for $Y^\top$ shows that \eqref{eq:obstruction} amounts to
\begin{equation}\label{eq:gramobs}
 y_B\perp y_{B'}\quad(B\cap B'=\varnothing),\qquad
 \sum_{B\cap A=\varnothing} C_{A,B}y_B=0\quad(A\in L).
\end{equation}
For fixed vectors the second condition gives a linear space of $C$ of
codimension $\sum_{A\in L}\dim\spn\{y_B:A\cap B=\varnothing\}$,
since the entries in different rows are independent variables.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:extreme}
For fixed $C$, a nonzero obstruction $YY^\top$ spans an extreme ray
of the obstruction cone if and only if the symmetric $r\times r$
solutions of $y_B^\top Z y_{B'}=0$ on disjoint pairs are precisely
the multiples of $I_r$.
\end{lemma}
\begin{proof}
For a nonscalar solution, $I_r\pm tZ$ are positive definite for small
$t>0$. Lifting them by $Y$ decomposes $2YY^\top$ into nonproportional
obstructions. Conversely in any positive semidefinite decomposition
of $YY^\top$ each summand kills its kernel, by testing vectors there.
Its range lies in $\operatorname{im}Y$ and a left inverse gives a unique
representation $YZY^\top$. Disjoint-pair support gives the asserted
equations. If only scalar solutions exist, every summand is proportional.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Local rank and fixed projective directions}

\begin{lemma}[Projection packing, EFF {\cite[Theorem~3]{eff}}]\label{lem:packing}
Assign subspaces $V_B\subseteq\R^r$ to faces of a downset, with
$V_\varnothing=0$ and $V_B\perp V_{B'}$ for disjoint faces. Then
$\sum_{B\in\D}\dim V_B\le r\Delta(\D)$.
\end{lemma}
\begin{proof}
For every $T\subseteq[n]$, including those outside $\D$, define
\[
 P_T=\operatorname{proj}_{\spn\{V_B:\ B\in\D,\ B\subseteq T\}} .
\]
The spans for $T$ and $\bar T$ are orthogonal. The matrix
$F(T)=P_T-P_{\bar T}$ has mean zero by complementation, and its squared
Hilbert--Schmidt norm is at most $r$ by the orthogonal splitting into
its $+1,-1,0$ eigenspaces.

The Walsh characters $\chi_T(A)=(-1)^{|T\cap A|}$ are orthonormal for
uniform mean by cancellation at a point of a symmetric difference, and
their number gives a basis. Let the symmetric operator on cube functions
with values in $\R^r$ act by $F(T)$ at frequency $T$. By Fourier
inversion its $(A,B)$ block is $\widehat F(A\triangle B)$ with the
uniform-mean transform. For nonempty $S$ fix $i\in S$. Among ordered
pairs $(A,B)$ in $\D$ with $A\triangle B=S$, precisely one member
contains $i$, and specifying that member and its position determines
the pair. There are at most $2\Delta$ such pairs. Since $\widehat
F(\varnothing)=0$, Parseval entry by entry bounds the squared
Hilbert--Schmidt norm of the principal restriction to $\D$ by
\[
 2\Delta\sum_S\|\widehat F(S)\|_{\rm HS}^2
 =2\Delta\,\EE_T\|F(T)\|_{\rm HS}^2\le2r\Delta .
\]

For each $u\in V_B$ the cube functions $\one_{A\subseteq B}u$ and
$(-1)^{|A|}\one_{A\subseteq B}u$ have Fourier support where
$T\cap B=\varnothing$ and $B\subseteq T$, respectively, by summing over
subsets of $B$. In the first case $u$ lies in the range of $P_{\bar T}$,
in the second in that of $P_T$. Thus the functions are eigenvectors
with eigenvalues $-1$ and $+1$. They are supported on $\D$ by heredity
and remain eigenvectors of the principal restriction. For each sign
choose a basis at every $V_B$. These functions are independent by
triangularity of the subset indicators, with a nonzero diagonal sign.
The sum of squared eigenvalues is therefore at least
$2\sum_B\dim V_B$. Comparing the two estimates proves the result.
\end{proof}

Assigning a common line to all members of an intersecting family and
zero to all other faces recovers the ordinary star bound. Allowing
different directions gives a stronger restriction on each group of
outside columns.

\Needspace{6\baselineskip}
\begin{proposition}\label{prop:local}
Fix a maximum-star center. For every disjoint-orthogonal assignment of
nonzero vectors to an outside support and every subfamily $T$ of that
support, put $r_A(T)=\dim\spn\{y_B:B\in T,\ A\cap B=\varnothing\}$.
Then
\[
 \sum_{A\in L}r_A(T)\ge|T|.
\]
For any prescribed projective directions of these vectors, a generic
supported $C$ excludes every choice of nonzero scales and signs in those
directions. Here generic means outside a proper algebraic zero set.
\end{proposition}
\begin{proof}
Let $W$ be the span of the vectors in $T$, of dimension $r$. Assign
their lines to the faces in $T$, and to each $v+A$ assign in $W$ the
orthogonal complement of the span defining $r_A(T)$. All other spaces
are zero. Cross pairs satisfy the orthogonality condition by construction
and two star faces always meet. Lemma~\ref{lem:packing} gives
$|T|+\sum_A(r-r_A(T))\le rd$, which gives the inequality.

Now fix the vectors up to scaling and choose representatives. In
$\bigoplus_{A\in L}W$ let $H_B$ consist of independently scaled copies
of $y_B$ in the disjoint rows and zeros elsewhere, taking $W$ to span
the whole support. Then $\dim\sum_{B\in T}H_B=\sum_A r_A(T)$.
The linear form of Rado's independent transversal theorem
\cite{rado} gives independent representatives in the $H_B$.
We include the short induction. The cases of zero and one space
are immediate. If a nonempty proper subcollection is tight, choose
independent representatives there. They span its sum, and quotienting
by it preserves the inequalities on the remaining spaces by applying the
original inequalities to unions with the tight set. Lift independent
representatives in the quotient. If no proper subcollection is tight,
choose any nonzero representative in the last space and quotient by its
line. The remaining nonempty subcollections each had one dimension of
slack, so induction again applies.

Such a representative is exactly $(C_{A,B}y_B)_A$. Independence gives
a maximal minor which is a nonzero polynomial in the allowed entries
of $C$. Off its zero set no nontrivial scaling solves \eqref{eq:gramobs}.
In rank one there are only finitely many intersecting supports and one
projective direction, so a product of finitely many minors excludes them
simultaneously. In higher rank the exceptional polynomial may depend on
the projective configuration.
\end{proof}

\subsection{An extreme rank-two obstruction on the Fano downset}

Let the facets be $t+\{0,1,3\}$ on $\mathbb Z/7\mathbb Z$. Their subpairs
have cyclic distances one, two and three, and the translates cover all
pairs. For each $t$ take a disjoint class
\[
 t+\{0,1,3\},\qquad t+\{2,4\},\qquad t+\{5,6\}.
\]
The pairs used as class members exhaust the distances two and one.
The seven distance-three pairs and all singletons give the remaining
three classes
\[
 (36,14,0,2,5),\qquad (03,26,15,4),\qquad (04,25,1,3,6).
\]
Thus $35$ nonempty faces partition into ten classes each meeting the
$0$-star. We also use the augmentation obtained by adding nine disjoint
classes of triples.
\[
\begin{array}{lll}
 (012,345)&(014,236)&(016,245)\\
 (024,135)&(025,134)&(034,125)\\
 (036,145)&(046,123)&(056).
\end{array}
\]
Each adds a different $0$-triple and no repeated outside face, so the
augmented downset has $52$ nonempty faces and a tight $19$-class
partition. Its outside triples include both $156$ and $236$ above the
missing link pairs $15,23$. By Proposition~\ref{prop:pertrank} a rank-one
change of $C_0$ fails here.

\Needspace{6\baselineskip}
\begin{proposition}\label{prop:fano}
On the Fano downset at $v=0$ there exists a rational $C$ injective on
every intersecting coordinate support and admitting an extreme rank-two
positive semidefinite obstruction.
\end{proposition}
\begin{proof}
Index link rows by the star faces, one per original color. Use the
coordinate vector of its color for each outside column except
$156,34,36,14$. On these four replace the columns by
\[
\begin{array}{c|rrrr}
 &156&34&36&14\\ \hline
 02&-2&1&1&1\\
 0 &-3&3&1&2
\end{array}
\]
with zeros elsewhere. Both rows are disjoint from each special face.
The first two belonged to the $02$ class, the last two to the $0$ class.
An intersecting family meets each old class at most once. With no special
column the selected vectors are distinct coordinate vectors. With one
special column its original color coordinate is nonzero and unused by
the others. With two special columns both old color coordinates are free
and the six possible two-row determinants in lexicographic pair order are $-3,1,-1,-2,-1,1$. This proves injectivity on every
intersecting support.

Give the special faces the rows $(1,0),(0,1),(1,1),(1,-2)$ of a matrix
$Y$, zero on the other faces. Direct multiplication gives $CY=0$.
The two disjoint special pairs are the first two and the last two.
Their inner products in $\diag(2,1)$ are zero, so
$Y\diag(2,1)Y^\top$ is a rational obstruction of rank two. For a symmetric
middle matrix, the first disjoint pair forces the off-diagonal to vanish
and the last requires its first diagonal to be twice its second. Thus the
allowed middle space is the line through $\diag(2,1)$. Factoring this
positive metric, Lemma~\ref{lem:extreme} proves extremality.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Generic cross-blocks and exact minor certificates}
\label{sec:genericproof}

\begin{theorem}\label{thm:generic}
On the Fano downset, the full rank-three downset on seven points, the
four-cycle downset and the nine-class augmentation of Fano, a generic
supported loopless $C$ at $v=0$ admits a strictly negative outside
compression. Indeed every symmetric $X$ with $CX=0$ and zeros on disjoint
pairs is zero. The conclusion holds almost surely for independently
sampled entries with densities.
\end{theorem}
\Needspace{6\baselineskip}
\begin{corollary}\label{cor:genericblock}
On Fano and its nine-class augmentation an asymmetric change confined
to $(1,2)$ suffices. On the four-cycle downset a change confined to
$(1,3)$ suffices. On $\D_{52}$ a change confined to $(1,2)$ suffices.
In each case the line $C_0+\eps(\widehat C-C_0)$ succeeds for every
sufficiently small nonzero real $\eps$ and at $\eps=1$.
\end{corollary}

\begin{proof}[Proof of Theorem~\ref{thm:generic} and Corollary~\ref{cor:genericblock}]
At a disjoint position $(j,k)$ of each prescribed block use
\eqref{eq:modmatrix}. In an unrestricted test use the residue at
\emph{every} disjoint position. Let $C_i$ restrict the columns of this
integer matrix to all outside faces through $i$. Full column rank of
each $C_i$ forces every singleton column, hence row, of $X$ to vanish
as in Theorem~\ref{thm:52}. Remove the singleton columns of $\widehat C$
without changing the original indexing of its weights. Denote the
result by $C'$. Select independent original rows of $C'$ and let $V'$
be a basis of the kernel of those rows. Its span contains the range of
the surviving $X'$. By symmetry and a left inverse $L'$ for $V'$,
$X'=V'ZV'^\top$ with $Z=L'X'(L')^\top$ symmetric. Thus dropping an
extra row of $C'$ in this test is legitimate.

For each disjoint remaining pair of faces $i<j$ form the equation
$V'_i Z(V'_j)^\top=0$, where subscripts denote rows. The coefficient of
upper triangular entry $(a,b)$, $a\le b$, is
\begin{equation}\label{eq:modcoefficient}
 V'_{ia}V'_{jb}+\one_{a<b} V'_{ib}V'_{ja}.
\end{equation}
Full column rank of this equation matrix forces $Z=0$. Table~\ref{tab:minors}
gives the finite certificates. In column $C'$ we list the number of
selected rows and the number of surviving columns. The equations column
gives the number of disjoint-pair equations and their number of
unknowns. Each terminal equation minor uses \emph{every} unknown. In the
four-cycle $(1,3)$ row, $17$ of the $18$ rows suffice. Note that the two
distinct $52$-nonempty-face downsets (the nine-class Fano augmentation
and $\D_{52}$) have $83$ and $84$ disjoint-pair equations, respectively.
\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llcrcrr@{}}
\toprule
Downset & Block & Point-star minors in order & $C'$ & Minor & Equations & Minor\\
\midrule
Fano & all & $70,3,43,97,86,40$ & $10\times19$ & $46$ & $57\times45$ & $12$\\
Full & all & $57,91,27,59,78,61$ & $22\times35$ & $49$ & $115\times91$ & $16$\\
Four-cycle & all & $79,12,16,60,85,19$ & $18\times19$ & $98$ & $57\times1$ & $66$\\
Augmented & all & $63,57,62,25,51,13$ & $19\times27$ & $30$ & $83\times36$ & $93$\\
\midrule
Fano & $(1,2)$ & $20,38,58,53,10,79$ & $10\times19$ & $36$ & $57\times45$ & $49$\\
Augmented & $(1,2)$ & $41,17,26,31,66,67$ & $19\times27$ & $3$ & $83\times36$ & $3$\\
Four-cycle & $(1,3)$ & $22,46,27,10,8,100$ & $17\times19$ & $41$ & $57\times3$ & $13$\\
$\D_{52}$ & $(1,2)$ & $94,39,90,99,7,41$ & $19\times27$ & $85$ & $84\times36$ & $43$\\
\bottomrule
\end{tabular}
\caption{Pivot-order determinants in $\mathbb F_{101}$. The six point
stars are taken on the outside columns in order $1,\ldots,6$.}
\label{tab:minors}
\end{table}

Here is the complete arithmetic rule for the table. Use increasing face
codes and lexicographic order for both kinds of index pairs. In each
rectangular reduction start with $h=0$ and product $p=1$. Scan columns
left to right. If the current column vanishes at and below row $h$,
skip it. Otherwise take the first nonzero row at or below $h$ and swap
it to $h$, carrying its original index. Multiply $p$ by the pivot,
normalize the pivot row and clear the column from \emph{every} other
row. Record the chosen original row and column, increment $h$, and
continue in $\mathbb F_{101}$. The selected original rows in selection
order and columns in pivot order have determinant $p$. In this row order
the elimination uses only row additions and the recorded pivot
divisions. This specifies signs even when the original row order changes.
Use this procedure first on each $C_i$, then on $C'$. In $V'$ put an
identity on the free coordinates in increasing order, and the negatives
of the reduced free entries on pivot coordinates. Finally reduce the
rows \eqref{eq:modcoefficient} by the same procedure. For example the
full Fano cross minor uses columns $0,\ldots,9$ and original rows
$0,2,1,3,4,5,6,7,8,9$. Its determinant is $46$ in that order, $55$ in
natural order.

For the lift to characteristic zero use the selected rows and pivot
columns of $C'$ as a square subsystem. Its determinant is a unit modulo
$101$, so solving it over $\Q$ gives kernel coordinates reducing to
those used in the last test. Thus the nonzero residues imply the required
real ranks. The outside compression map is surjective by the trace-dual
argument of \eqref{eq:rationalD}, and that formula supplies a rational
outside matrix for the specified $\widehat C$. In the unrestricted
four-cycle case its full loopless kernel has dimension seven.

The same choices of minors work on a real algebraic open set. Indeed
their product, after clearing powers of the selected cross minor and
including that minor as a factor, is a polynomial nonzero at
$\widehat C$. On the permitted affine space its zero set has measure
zero. To see this, induct on the number of coordinates, discard the
zero set of a nonzero coefficient in the last variable, and use the
finite root bound in that variable and integration over bounded boxes.
This proves the generic and almost-sure statements. Restricting to
$C_0+\eps(\widehat C-C_0)$ gives a polynomial nonzero at $1$, hence
with finitely many real roots. This proves the assertions for small
nonzero parameters and completes the certificates in
Proposition~\ref{prop:cycle} and Theorem~\ref{thm:52}.
\end{proof}

\Needspace{14\baselineskip}
\subsection{Many symmetric solutions can all be indefinite}

\begin{proposition}\label{prop:dimension}
In the full rank-three downset on $k+1$ points, $k\ge8$, every cross-block
admits a space of symmetric homogeneous solutions, vanishing also on
every outside singleton row and column, of dimension at least
\[
 \frac{k^2-8k+3}{4}\binom{k}{3}+\binom{k+1}{2}.
\]
At nine points the bound is $78$. For any tight cross-block every nonzero
solution in this space is indefinite.
\end{proposition}
\begin{proof}
Against $1+k+\binom k2$ link rows, the remaining outside pairs and
triples give $\binom k2+\binom k3$ columns. Choose an $h$-dimensional
subspace of their kernel, $h=\binom k3-k-1$, with basis matrix $V'$.
The lift $Z\mapsto V'ZV'^\top$ is injective by a left inverse. There
are
\[
 e=3\binom k4+10\binom k5+10\binom k6
\]
disjoint-pair equations, by choosing the union and partitioning it into
a pair and a pair, a pair and a triple, or two triples. Thus at least
$\binom{h+1}2-e$ dimensions survive. Extend by zeros on the singletons.
To evaluate the difference put $t=\binom k3$. Group pairs of distinct
triples by their union size to get
$\binom t2=6\binom k4+15\binom k5+10\binom k6$. Now
$\binom{t-k}2=\binom t2-kt+\binom{k+1}2$ and
$kt=3t+4\binom k4$. Substitution leaves
$-\binom{k}{4}+5\binom{k}{5}-3t+\binom{k+1}{2}$. Applying the
successive binomial ratios gives
\[
 \binom{h+1}{2}-e=\frac{k^2-8k+3}{4}\binom{k}{3}+\binom{k+1}{2}.
\]
It is positive for $k\ge8$ and gives $78$ at $k=8$. The downset is a
near-cone, so a tight cross-block exists. For any such block a
semidefinite nonzero solution of either sign would, up to negation,
contradict Lemma~\ref{lem:block}.
\end{proof}

\section{A bounded-rank barrier to fourth-moment bounds}\label{sec:fourth}

\Needspace{6\baselineskip}
\begin{theorem}\label{thm:fourth}
Suppose $\HH\subseteq\D^*$ consists of $N\ge1024$ sets of size at most
four. If $\Kn(\HH)$ contains no $C_4$ as a subgraph, then
$\Delta(\D)\ge\lceil N/4\rceil$. The ambient downset may have any rank.
\end{theorem}
\begin{proof}
Suppose $\Delta<N/4$. A member of size at most three meets at most
$3\Delta$ members, counting itself, hence has degree greater than $N/4$.
Two vertices have at most one common neighbor, so
$\sum_B\binom{\deg B}{2}\le\binom N2$. The number of members of size at
most three is at most $16(N-1)/(N-4)\le17$. The minimum degree $d$ satisfies
$d(d-1)\le N-1$, so $d\le\sqrt N+1$. A minimum-degree member meets
$N-d$ members, covered by its at most four point-stars. Some $x$ belongs
to $m\ge(N-d)/4\ge N/5$ members, of which at least $m-17\ge N/6$ are
four-sets.

Deleting $x$ from these four-sets gives distinct triples. If $p$ is
the size of their two-element shadow, then $\binom p2\ge3(m-17)$.
Indeed each triple yields three pairs of distinct two-subsets and their
union recovers the triple. Hence $p\ge\sqrt{6(m-17)}\ge\sqrt N$.
Adjoining $x$ to the shadow gives $p$ distinct three-sets in $\D_x$,
and at most $17$ already occur among the $m$ members of $\HH_x$. Thus
\[
 \Delta\ge m+p-17\ge(N-d)/4+\sqrt N-17>N/4 ,
\]
using $d\le\sqrt N+1$ and $\sqrt N\ge32$. This contradiction gives the
ceiling by integrality.
\end{proof}

Kwan and Wigderson's fourth-moment theorem gives
$\nn(W)\ge(\sqrt3-3/2)N$ on a $C_4$-free graph and
$\nn(W)\ge N/4$ at girth at least five \cite[Theorem~1.7]{kw}.
Restricting an ambient matrix to $\HH$ and applying interlacing passes
these lower bounds to the ambient graph. In the range of
Theorem~\ref{thm:fourth} both numerical bounds are at most the
ambient star, even after integer rounding.

\section{Finite certificates and verification}\label{sec:checks}

The cycle partition of $D_1$ and the minors in Table~\ref{tab:minors}
are finite certificates. The proofs for arbitrary tag size use the
matching, orbit counts and tail estimates of
Section~\ref{sec:separation}. The \href{https://github.com/zxcipo753/inertia-bounds-separating-eff-conjecture-i-from-theta-prime}{accompanying Python programs} use
integers, rational arithmetic and $\mathbb F_{101}$. They construct
all $96$ labeled base cycles, check every inner product on the $32$
old traces, and verify the rational comparisons in
Sections~\ref{sec:finitegram}--\ref{sec:unscaled}. For word tags they
construct the products at $h=1,2$. For the cutoff they check eleven-bin
multiplicities at $d=1,2,3,5,8,11$ and enumerate the distinct images
in a five-bin example.

The check of Theorem~\ref{thm:one} concerns the change of center.
Among the $6{,}894$ labeled downsets on five points containing all
five singletons, $4{,}405$ have a point with one defect. At all $7{,}070$ maximum centers of these families the
nonisolated residual is empty or a tree with distinct edge labels.

For the finite matrix certificates we use the following convention.
Reduce the cross matrix over $\Q$ from left to right in increasing
face-code order with the first available nonzero pivot row. Put an
identity on the free coordinates and solve for the pivot entries to
form a kernel basis $V$. In the unrestricted four-cycle example and
the restricted $\D_{52}$ example the programs solve the compression
equations using the first independent columns of $A$ in lexicographic
edge order, setting all other coefficients to zero.
This solves $Ad=\vech(-I)$ by column selection in place of the
right inverse in \eqref{eq:rationalD}. Direct substitution gives $V^\top D_{\rm out}V=-I_7$ and $-I_{14}$,
respectively.

For the remaining certificates start with $K=-V^\top DV$. Record
$p=K_{11}$ and replace the remaining block by
$(K_{ij}-K_{i1}K_{1j}/p)_{i,j>1}$. Strict positivity of all recorded
pivots is equivalent to negative definiteness of the compression.
The first table uses the auxiliary empty coordinate, $\eps=1/2$
and the admissible $A_i$ of smallest face code at each active $i$.
Nullity refers to \eqref{eq:affineD} before a repair. The last two
columns use the final outside matrix.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Example & $\Delta$ & $|U|$ & $b$ & $\rank E(H)$ & Nullity & Pivots & Minimum\\
\midrule
Defective singleton & 3 & 5 & 1 & 2 & 0 & 2 & $2$\\
Seven points, one defect & 21 & 40 & 1 & 5 & 0 & 19 & $462/415$\\
Seven-point path & 19 & 34 & 3 & 5 & 0 & 15 & $123/211$\\
Two defects, repaired & 14 & 20 & 2 & 5 & 1 & 6 & $6/17$\\
\bottomrule
\end{tabular}
\end{center}
For the repaired six-point example the full pivot sequence is
$1,3/4,11/12,17/44,6/17,25/6$.

\Needspace{13\baselineskip}
For the repeated-direction family order $v,x,y,i_1,\ldots,i_q$ first
and use the smallest simplex $W$ with $2^{|W|}-1\ge2q$. Give $xi_j$
in increasing $j$, then $yi_j$ in increasing $j$, the first $2q$
nonempty simplex faces in code order. The insertion checks are
\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Insertion & $\gamma$ & Pivots & Minimum\\
\midrule
Four-cycle facet matching & 1 & 8 & $1$\\
Height three, four inserted faces & 1 & 7 & $14/39$\\
Two repeated directions & 1 & 6 & $8/21$\\
Three repeated directions & 1 & 8 & $11/39$\\
\bottomrule
\end{tabular}
\end{center}
The dyadic termination proof in Theorem~\ref{thm:insert} applies to
arbitrary inputs satisfying its hypotheses. The entries $\gamma=1$ here
are finite rational certificates for the indicated inputs.

\section{Concluding remarks and open problems}

The two infinite families separate Conjecture~I from Conjecture~H and
from $\vartheta'$ on full downsets. Conjecture~I for an arbitrary downset
remains open. The unrestricted inertia on LaPierre's original $92$-point
and both $89$-point downsets is also open. For the first of these,
Theorems~\ref{thm:invariant} and~\ref{thm:degree} impose independent
requirements on a tight matrix. In the other two examples the split and
cyclic boundary layers admit smaller permutation groups. Which of their
symmetries can a tight matrix retain?

The product formula suggests a density question. For a tightly
certified base $D$, does $\Delta(E)/|E|\le\Delta(D)/|D|$ suffice for
$\Iner(G(D\times E))=\Delta(D)|E|$? The permutation condition, a sparse
cutoff and the balanced-cube construction all give sufficient cases.
The general density question remains open even for two shifted factors.
For the plain cutoffs the orbit construction gives a replication
factor at most exponential in $N$. Can one fix a single $\rho$ in
$D_\rho$ along an unbounded sequence of these cutoffs?

\Needspace{9\baselineskip}
At a maximum star the full problem asks whether there is a supported
$C$ whose obstruction cone \eqref{eq:obstruction} is trivial. The
rank-one change, insertion theorem and finite minor tests give several
ways to choose $C$. Rank three, residual height two, and $b=2$ each
remain open in general. Proposition~\ref{prop:dimension} shows why
excluding all symmetric solutions, a convenient sufficient condition
on small examples, cannot settle even the full rank-three downsets
on larger grounds. The sign of the solution space is essential.

\Needspace{10\baselineskip}
\section*{Author contributions and use of AI}

Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. An AI assistant (Antigravity) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}